\documentclass[a4paper,11pt]{article}
\usepackage[margin=24mm,top=23mm,bottom=24mm,headheight=16pt,headsep=12pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,microtype,booktabs,array,fancyhdr,xcolor,titlesec}
\usepackage[shortlabels]{enumitem}
\definecolor{ink}{HTML}{15334A}
\definecolor{teal}{HTML}{006760}
\definecolor{quiet}{HTML}{4A6371}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksopen=true,bookmarksopenlevel=1,
pdftitle={Effective finiteness of Diophantine quadruples with nonsquare shift},
pdfsubject={Problem 1.7(d) on Dujella's list}]{hyperref}
\titleformat{\section}{\color{ink}\large\bfseries}{\thesection.}{.6em}{}
\titleformat{\subsection}{\color{ink}\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{2.6ex plus 1ex minus .3ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .6ex minus .2ex}{.7ex}
\setlist{nosep,leftmargin=1.6em,topsep=2.5pt,itemsep=2pt}
\allowdisplaybreaks[2]
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\RR}{\mathbb R}\newcommand{\OO}{\mathcal O}
\newcommand{\bb}{\mathcal B}\newcommand{\dd}{\mathrm d}
\newcommand{\wt}{\operatorname{wt}}\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\den}{\operatorname{den}}
\newcommand{\num}{\operatorname{num}}\newcommand{\Norm}{\operatorname{N}}
\newcommand{\res}{\mathcal R}
\newcommand{\eqn}[1]{\eqref{eq:#1}}
\newcommand{\sect}[1]{\S\ref{#1}}\newcommand{\pg}[1]{p.~\pageref{#1}}
\newcommand{\run}[1]{\par\smallskip\noindent\textbf{\color{teal}#1.}\enspace}
\newcommand{\step}[2]{\subsection{#2}\label{#1}}
\newcommand{\statement}[2]{\par\medskip\noindent\phantomsection\label{#1}\textbf{\color{teal}#2.}\enspace}
\newcommand{\qedmark}{\unskip\nobreak\hfill\(\square\)}

\title{Effective finiteness of Diophantine quadruples with nonsquare shift}
\author{Goran Dražić}
\date{21 December 2026}
\hypersetup{pdfauthor={Goran Dražić},pdfkeywords={Diophantine quadruples, D(n)-tuples, Pell equations, effective finiteness, linear forms in logarithms, interpolation determinants}}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\small\sffamily\color{teal}AI-ASSISTED PREPRINT\hfill\@date}\par
  \vspace{2mm}
  \noindent{\color{ink}\fontsize{21}{26}\selectfont\bfseries\@title\par}
  \smallskip
  \noindent{\large\bfseries\@author}\par
  \vspace{1mm}
  \noindent{\color{teal}\hrulefill}\par
  \smallskip
}
\makeatother
\renewenvironment{abstract}{\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}

\begin{document}
\setlength{\abovedisplayskip}{5.8pt plus 2pt minus 1.5pt}
\setlength{\belowdisplayskip}{5.8pt plus 2pt minus 1.5pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt}
\thispagestyle{empty}

\maketitle
\begin{abstract}
For each nonsquare integer \(n\), we propose an effective proof that there are only finitely many
\(D(n)\)-quadruples of positive integers. The argument combines the five near-squares theorem
of Dujella, Kazalicki and Slijepčević with a descent for nonsquare shifts based on Pellian
equations. We give explicit bounds for the third entry, the logarithm of the largest entry and
the total number of quadruples. For every nonzero integer shift we also bound the number of
extensions of three fixed positive integers in terms of a divisor function and a logarithm.
\end{abstract}

\section{Main results}\label{map}
A \(D(n)\)-quadruple is a set of four distinct positive integers such that the product of any
two, increased by \(n\), is a square. We allow zero as a square. Order the entries as
\(a<b<c<d\), and write \(D_{4,n}(X)\) for the number of such sets with \(d\le X\) and
\(D_{4,n}(\infty)=\sup_X D_{4,n}(X)\). Put \(N=|n|\), \(\bb=100N\). We write
\(\log\) for the natural logarithm.

\statement{main}{Theorem 1}
For every nonsquare integer \(n\) there are only finitely many \(D(n)\)-quadruples.
More precisely, put \(A_*=10^{354}\) and \(X_*=\bb^{A_*}\). Then
\[
 \boxed{\quad c\le X_*,\qquad \log d<\bb^{\,10^{102}},\qquad
 D_{4,n}(\infty)<X_*^{\,1.005}.\quad}
\]
In particular, there is a finite procedure for listing all the quadruples for a given \(n\).

This addresses Dujella's Problem 1.7(d) \cite{D}, posed also in
\cite[Conjecture 1]{DP} and \cite[Conjecture 1.5.2]{book}. The main step is to turn
a bound for \(d\) in terms of \(c\) into an absolute bound for \(c\) at fixed shift.

\statement{descent}{Theorem 2 (descent)}
For every positive integral \(D(n)\)-quadruple with nonsquare \(n\)
and every integer \(K\ge2\),
\begin{equation}\label{eq:descent}
              d\le c^K \quad\Longrightarrow\quad
              \log c\le10^{54}K^3\log\bb .
\end{equation}

\run{Proof guide}
For qualitative finiteness it suffices to read \sect{strategy} and Sections~\ref{scale}--\ref{ledger}.
The explicit bounds use Appendix~\ref{power} and \sect{ext}.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
Argument & Main ingredient & Page\\
\midrule
\hyperref[scale]{Quantitative descent} & Logarithmic separation and Pell reductions & \pageref{scale}\\
\hyperref[local]{Local gap} & Boundary pairs and a quadratic identity & \pageref{local}\\
\hyperref[common]{End of the descent} & The common entry and repetitions & \pageref{common}\\
\hyperref[ledger]{Verification of allowances} & Size and denominator estimates & \pageref{ledger}\\
\hyperref[bennett]{Widely separated entries} & A refinement of Dujella's Lemma 5.2.6 &\pageref{bennett}\\
\hyperref[ext]{Fourth entries and counting} & Units, logarithms and quadratic norms &\pageref{ext}\\
\hyperref[extension]{Fixed triples (Theorem 3)} & A determinant gap and unit spacing &\pageref{extension}\\
\hyperref[power]{Explicit five near-squares theorem} & Two interpolations &\pageref{power}\\
\hyperref[resproof]{Simultaneous approximation} & Residues and an exact determinant &\pageref{resproof}\\
\bottomrule
\end{tabular*}
\end{center}
For arbitrary \(n\ne0\), \sect{bennett} proves \(d<c^{37}\) when \(c>(bN)^{11}\).
Theorem~3 and Proposition~4 bound extensions without assuming that \(a,b,c\)
already form a \(D(n)\)-triple.

\clearpage

\step{strategy}{Reduction to the descent}
First suppose \(pq=l^2\) for \(p<q\) among \(a,b,c\). Write \(X_i=\sqrt{id+n}\).
Then
\begin{equation}\label{eq:sqprod}
       (qX_p-lX_q)(qX_p+lX_q)=nq(q-p)\ne0.
\end{equation}
Both factors are nonzero integers. Hence \(X_p\le N(q-p)\) and
\(d\le N^2c^2+N<c^3\) for \(c>\bb^2\).

If \(ab,ac,bc\) are nonsquares, \cite[Theorem 7.5]{S} provides an absolute
integer \(K_0\ge2\) for which \(c\ge K_0,\ N\le c^{1/K_0}\) imply
\(d\le c^{K_0}\). This applies to either sign of \(n\), since the five
products \(ac,bc,ad,bd,cd\) are each within \(N\) of a square.
Together with \eqn{sqprod} and Theorem 2 this already bounds \(c\) in
terms of \(n\). Each remaining triple has finitely many extensions by
Siegel's theorem applied to
\[
                   y^2=(ax+n)(bx+n)(cx+n),
\]
as in \cite[\S5.2, (5.8)]{book}. The roots are distinct because \(n\ne0\).
The map sends \(d\) to \(x=d\), with \(y=X_a X_b X_c\). This ends the
qualitative proof, once Theorem 2 is proved.

\run{Numerical bounds}
The exponent in \cite[Theorem 7.5]{S} is unspecified.
Appendix~\ref{power} proves that we may take \(K_0=10^{100}\) for
\(c\ge\bb^{K_0}\). In this range the preceding alternatives give
\[
          c\le\bb^{10^{54}K_0^3}=X_*,\qquad
          \log d\le 10^{454}\log\bb<\bb^{10^{102}} .
\]
In the remaining range \(c<\bb^{K_0}\), the bound on \(c\) already holds.
By \sect{fixed}, \(\log d<(\bb c)^{30}<\bb^{10^{102}}\), since
\(30(K_0+1)<10^{102}\). The count and enumeration follow in \sect{global} from the
height and the pair estimate of \sect{count}. Theorem~3 gives a second proof
of the count using only the bound for \(c\). The wide-gap estimate of
\sect{bennett} and the unit-equation estimate of \sect{unitcount} are
independent results for nonzero shifts.

The proof below adapts the two interpolations and the comparison of
reduced coordinates in \cite[\S\S7--8]{S}. For the determinant method see also \cite{R}. The power estimate without
a specified exponent is theirs. The issues particular to a nonsquare
shift include excluding rational square roots of \(n\), retaining signs
in inverse powers, and controlling denominators after a second reduction.
All results needed from \cite{S} for the explicit bounds are proved here.

\section[Logarithms and Pell reductions]{Logarithms and the two reductions}\label{scale}
\phantomsection\label{sep}
Suppose that \eqn{descent} fails. Replacing \(K\) by
\(\lceil\log d/\log c\rceil\) preserves the strict violation, and
\begin{equation}\label{eq:false}
 (K-1)\log c<\log d\le K\log c,\quad
 \log c>10^{54}K^3 L,\qquad L=\log\bb .
\end{equation}
We will use an auxiliary vector of four numbers in place of the logarithms.
Only the vector is changed. All identities and denominator estimates refer
to the original rationals.

\step{projection}{Separating the logarithms}
Put \(G=10^{13}K\), \(R=10^6K\), \(x=(\log a,\log b,\log c,\log d)\).
Start at \(y=x\), \(W=L\). While an integer vector \(v\) of Euclidean
length at most \(R\) satisfies \(0<|v\cdot y|\le GW\), project \(y\)
orthogonally onto its kernel \emph{within the intersection of the
previous kernels}. If \(v^\perp\) is the component perpendicular to
the span of the earlier normals and \(r=\|v^\perp\|_2\), the update is
\[
 y\longleftarrow y-\frac{v\cdot y}{r^2}v^\perp,\qquad
 W\longleftarrow(1+G/r)W .
\]
Here \(r>0\) because \(v\cdot y\ne0\). Each step increases the rank.
The displacement is at most \(GW/r\), so \(\|x-y\|_2\le W\) persists.

After \(i\) steps the product of the \(r\)'s is the spanned volume.
Its square is the sum of squares of the maximal minors of the
integer matrix of normals, a positive integer. As \(r\le R\le G\),
multiplying \(1+G/r\le2G/r\) gives \(W\le(2G)^iL\). Rank four would
force \(y=0\). But
\[
    \log d>\tfrac12\,10^{54}K^4L>16\cdot10^{52} K^4L=(2G)^4L
\]
by \eqn{false}. Thus \(W\le(2G)^3L=8\cdot10^{39}K^3L<\log c\).

Write the final \(y=(A,B,C,D)\), \(Z=KW\), \(\Delta=10^{12}Z\).
For every \(v\in\Q^4\) with \(4v\in\Z^4\) and
\(\|4v\|_2\le R\), the form \(V=v\cdot y\) satisfies
\begin{equation}\label{eq:sep}
           V=0\quad\text{or}\quad |V|>GW/4=2.5\cdot10^{12}Z>\Delta .
\end{equation}
In particular \(0\le A\le B\le C\le D\le KC\), with \(C>0\).
A sign reversal of one of these integral comparisons would require
a change greater than \(GW\), whereas its change is at most \(RW\).

\step{rules}{Arithmetic conventions}
A nonzero number \(z\) has \emph{weight} \(V\), written \(\wt z=V\),
with allowance \(t\), when
\[
                    \big|\log|z|-V\big|\le tZ .
\]
An upper weight only asserts \(|z|\le e^{V+tZ}\), allowing zero.
A controlled denominator of a rational means
\(\log\den(z)\le tZ\), with the denominator positive and in lowest
terms. A \emph{small} rational satisfies
\[
 h(z)=\log\max\{|\num(z)|,\den(z)\}\le tZ .
\]
In particular the inverse of a nonzero small rational is small.
These are finite estimates. The verification in \sect{ledger} bounds each log error,
log denominator or height by \(2\cdot10^8Z\), well below
\(\Delta\). The coefficient lengths are checked in \sect{ledger}.
The following rules are used subject to that verification.

\run{Dominance}Weights add in a product and subtract in a ratio of
nonzero terms. A single term of strictly largest weight dominates,
by \eqn{sep}. Positive sums have the largest weight even at a tie.
We assign no lower bound to a cancelling sum without another argument.

\run{Rational lower bound}A nonzero rational of controlled denominator
has modulus at least \(e^{-tZ}\). Hence it cannot have a strictly
negative upper weight. A controlled denominator and upper weight zero
give small height by adding the allowances. An entry with weight zero
can consequently be inverted at small cost.

\run{Exact division}Suppose \(F/c=R_0\) and the displayed expression
for \(R_0\) controls its denominator. If \(F\) has upper weight
strictly below \(C\), then \(F=0\). For upper weight \(C\), \(F/c\)
is small. We will give the denominator expression in every such
division. The reciprocal of the large entry \(c\) is never treated
as small on the basis of its absolute value.

\run{Polynomial comparison}A polynomial with small rational
coefficients vanishing at a point of positive weight is identically
zero. Indeed after division by the leading coefficient all lower
coefficients are bounded by \(e^{2tZ}\), so every root has modulus
at most \(1+e^{2tZ}\) by summing a geometric series. The coefficients
may depend on the tuple. We hold them fixed for this test. The one
case with growing degree is estimated separately in \sect{repsign}.

\step{rational}{The auxiliary input}
\statement{auxlemma}{Lemma 1 (auxiliary quadruple)}
Fix a nonsquare integer \(n\), \(N=|n|\), an integer \(K\ge2\),
\(W\ge\log(100N)\), \(Z=KW\), and \(\Delta\ge10^{12}Z\).
Let \(y\in\RR^4\) satisfy the separation property
\[
 v\cdot y=0\ \text{or}\ |v\cdot y|>\Delta
 \quad\text{for every }4v\in\Z^4,\quad\|4v\|_2\le10^6K .
\]
There is no quadruple satisfying all the following hypotheses.
\begin{enumerate}[(a)]
\item The entries \(0<a<b<c<d\) are rational. Each denominator
divides \(N^{2K}\). For each pair \(p,q\) of distinct entries there
is a nonnegative rational square root of \(pq+n\) whose denominator
divides \(N^K\). A zero root is allowed.
\item The labels \(A,B,C,D\) are evaluations at \(y\) of integer
linear forms of Euclidean coefficient length at most \(8K\) each.
They satisfy
\[
          0\le A\le B\le C\le D\le3C,\qquad C>0 .
\]
\item Each log entry differs from its corresponding label by at most
\(50Z\). These labels are paired with the entries in increasing
order, with equality of labels permitted.
\end{enumerate}

We prove this lemma together with the cubic gap in \sect{gap}.
The auxiliary assumptions keep the inverse indices at most one.
Consequently no index of order \(K\) multiplies a label of length of order
\(K\). We apply the result once, in \sect{smaller}, only if the new
entries are distinct.

\step{reduction}{Pell equations and a gap from the book}
We prove the common local argument for two inputs. Use letters
\(a<b<c<d\), \(0\le A\le B\le C\le D\), \(C>0\) in the current order.
\begin{enumerate}[(i)]
\item The original quadruple and labels of \sect{projection}. Its entries
and roots are integral, the entry log errors are at most \(W\),
and \(D\le KC\).
\item A hypothetical quadruple with the data of
Lemma 1.
\end{enumerate}
For (i) retain \(W,Z,\Delta,K\) from \sect{projection}.
On (ii) these are the parameters of Lemma 1.
Here is the effect of \cite[Lemma 5.2.7]{book}, also \cite[Lemma 4]{size}.
Take \(Q_0=1\) on (i), \(Q_0=N^{2K}\) on (ii). The entries multiplied
by \(Q_0\) form a positive integral \(D(nQ_0^2)\)-quadruple since
\(Q_0\) clears the roots as well. If \(A>0\), then
\(\log a>\Delta-50Z\), whereas
\(\log(N^3Q_0^5)\le(3+10K)\log N\le12Z\).
Thus the required hypothesis \(Q_0a\ge |nQ_0^2|^3\) holds. We get
\begin{equation}\label{eq:bookgap}
 d>\frac{3.847bc}{N^2Q_0^3},\qquad D\ge B+C>C.
\end{equation}
Indeed, \(D<B+C\) would give \(B+C-D>\Delta\), while the first
inequality gives \(B+C-D\le150Z+2\log N+3\log Q_0<160Z\).
This disposes of a tied top label for positive lower labels. It does
not exclude \(D\le3C\). In fact the two-boundary computation below
also works with zero indices, so the gap quoted here is dispensable.
The constant-factor bounds in \cite[Lemma 5.2.8]{book} do not by
themselves separate weights.

Use the Pell equations of \cite[\S5.2.1, (5.10)--(5.11)]{book}.
A root on two entries of positive total weight has weight half the
sum, to error \(51Z\), since their product dominates \(N\).
On two zero weights it is small and may vanish. Put
\[
 r^2=ab+n,\quad s^2=ac+n,\quad t^2=bc+n,\qquad
 x_a^2=ad+n,\quad x_b^2=bd+n,\quad z^2=cd+n .
\]
For \(p=a,b\), write \(P=\wt p\), \(s_a=s,s_b=t\). Set
\[
 M_p=\begin{pmatrix}1+2pc/n&2cs_p/n\\2ps_p/n&1+2pc/n\end{pmatrix},
       \qquad \theta_p=(s_p+\sqrt{pc})^2/n .
\]
The determinant is one by \(s_p^2=pc+n\). The left eigenvectors
\((1,\pm\sqrt{c/p})\) have eigenvalues \(\theta_p^{\pm1}\), since
\((s_p-\sqrt{pc})(s_p+\sqrt{pc})=n\). Multiplying the two linear forms
shows that \(pZ_1^2-cX^2\) is preserved.

Let \(j=j_p\) be the least nonnegative integer such that
\[
                        D\le C+2j(P+C).
\]
Thus \(j\le K\) in (i) and \(j\le1\) in (ii). Define
\begin{equation}\label{eq:inv}
 \binom{W_p}{X_p}=M_p^{-j}\binom z{x_p},\qquad
             u_p=(W_p^2-n)/c .
\end{equation}
Preservation gives \(pW_p^2-cX_p^2=n(p-c)\), hence \(X_p^2=pu_p+n\).
We call \((W_p,X_p)\) the reduced pair for \(p\). The quantities
\(\theta_p\) and \(\sqrt{c/p}\) are used only for real estimates.

\phantomsection\label{denom}
Write \(Y_p=(W_p-z)/c\). On applying \(M_p^{-1}\) to \((W',X')\),
the change in the first component is \(2c(pW'-s_pX')/n\). On
input (i) each step introduces at most one factor \(N\) in the
denominator. Summing these changes after division by \(c\) shows
\[
  \den(W_p),\ \den(X_p),\ \den(Y_p)\ \mid\ N^j .
\]
In particular
\begin{equation}\label{eq:ufact}
      u_p=d+(W_p+z)Y_p,\qquad \den(u_p)\mid N^{2j}\ \text{on input (i)}.
\end{equation}

On input (ii) an index zero costs nothing. At index one,
\[
 Y_p=2(pz-s_px_p)/n,\qquad W_p=z+cY_p,\qquad
 X_p=x_p+2p(cx_p-s_pz)/n.
\]
Common denominator exponents of \(N\) are \(3K+1\) for \(Y_p\),
\(5K+1\) for \(W_p,X_p\) and \(8K+2\) for \(u_p\) by the same
factored formula. Each is at most \(10K\). These exponents follow
by adding under multiplication and taking the maximum under
addition, since all the denominators divide powers of the same integer.

\run{The reduced entry is positive}
If \(u_p=0\), \(W_p^2=n\), impossible by nonsquareness. For (i)
we have \(|u_p|\ge e^{-2Z}\), and for (ii) \(|u_p|\ge e^{-10Z}\).
Also \(u_p\ge-N/c\), which excludes a negative value since \(C>\Delta\).
In particular \(cu_p\) dominates \(N\). From \(W_p^2=cu_p+n\) we get
\begin{equation}\label{eq:Wlower}
 |W_p|\ge
 \begin{cases}
     e^{C/2-3Z} &\text{on input (i)},\\
     e^{C/2-50Z}&\text{on input (ii)} .
 \end{cases}
\end{equation}
For instance in (ii), \(cu_p\ge e^{C-60Z}\) and \(W_p^2\ge cu_p/2\).

\run{Two useful consequences}
First, \((W_a-W_b)/c=Y_a-Y_b\) has controlled denominator on both
inputs. Second, if \(X\) is any rational of controlled denominator
with \(X^2=p^2+n\), then \(P=0\). Otherwise
\[
         (|X|-p)(|X|+p)=n
\]
makes the first factor nonzero of strictly negative upper weight,
although it has controlled denominator by subtraction.

\step{boundary}{Boundary pairs and signs}
The sum and difference of
\[
  T_+=\theta_p^{-j}(z+\sqrt{c/p}\,x_p),\qquad
  T_-=\theta_p^{j}(z-\sqrt{c/p}\,x_p)
\]
are \(2W_p\) and \(2\sqrt{c/p}\,X_p\). Their product is
\(n(1-c/p)\). Write
\[
        V_+=(C+D)/2-j(P+C),\qquad V_-=C-P-V_+ .
\]
Then \(\wt T_+=V_+\), and \(T_-\) has upper weight \(V_-\).
The latter is two-sided if \(P<C\).

\run{Errors before taking powers}
For input (i) the log errors in \(|\theta_p|\) and
\(z+\sqrt{c/p}\,x_p\) relative to \(P+C,(C+D)/2\) are each at most
\(4W\). In fact \(|\theta_p|\) is \(pc/N\) times
\((1+\sqrt{1+n/(pc)})^2\), and the two positive summands in the
bracket are each between \(\sqrt{cd}/2\) and \(2\sqrt{cd}\).
Hence \(T_+\) costs at most \(4(j+1)W\le10Z\).
For \(T_-\) use the product and \(0<c/p-1<c/p\), with
\(c/p-1\ge c/(2p)\) when \(P<C\). This costs at most \(14Z\)
in all. On (ii) the initial errors are at most \(110Z\), so the
corresponding bounds are \(220Z,330Z\) since \(j\le1\).

\run{The dichotomy}
We have \(V_+\le C\) and \(V_-<C\). Indeed \(j>0\) gives \(V_+>-P\)
by minimality, and \(j=0\) gives \(V_+=C\). We call the \(p\) side
a \emph{boundary} precisely when
\begin{equation}\label{eq:boundary}
                   V_+=C,\qquad D=C+2j_p(P+C).
\end{equation}
Here \(T_+\) dominates, so \(W_p,X_p\) have common sign
\(\epsilon_p=(\sgn n)^{j_p}\). Both \(W_p,u_p\) have weight \(C\)
in modulus, using \(u_p=(W_p^2-n)/c\). The error for \(u_p\)
is at most \(50Z\) on (i), \(1000Z\) on (ii). Off a boundary,
\eqn{sep} and \eqn{Wlower} give
\begin{equation}\label{eq:away}
        |W_p|/c<e^{-\Delta/2},\qquad |W_p|>e^{\Delta/3}.
\end{equation}
To see the first bound of \eqn{away} explicitly, both \(V_+,V_-\)
are then below \(C-\Delta\). The error in the logarithm after
division by \(c\) is at most \(380Z\) in the upper estimate.
The second bound uses \(C>\Delta\).
No estimate from below for \(c-p\) was required when \(P=C\).

\phantomsection\label{signs}
More generally put \(\delta=\sgn n\). Since \(p<c\), \(z,x_p>0\)
and \(\sgn\theta_p=\delta\), we have
\[
  \sgn T_+=\delta^j,\qquad \sgn T_-=-\delta^{j+1}.
\]
Thus \(X_p>0\) for \(n>0\), whereas for \(n<0\) one has
\(\sgn W_p=(-1)^j\) and no fixed sign for \(X_p\) away from a boundary.
These signs refer to the unmodified pairs of \eqn{inv}.

\step{row}{An exact row for arbitrary starting coordinates}
For an arbitrary starting pair \((W',X')\) the first coordinate
\(Z_1\) of \(M_p^j(W',X')^{\rm t}\) is given by
\begin{equation}\label{eq:fwd}
 2Z_1=\theta_p^j(W'+\sqrt{c/p}\,X')
                 +\theta_p^{-j}(W'-\sqrt{c/p}\,X') .
\end{equation}
This follows by adding the two eigenvector identities. To compare
the two sides arithmetically, write the first row of \(M_p^j\) as
\[
  \left(1+2j^2pc/n+c^2 A_j,\quad 2jcs_p/n+c^2 B_j\right).
\]
Here \(A_j,B_j\) also depend on \(p\). Right multiplication by \(M_p\)
and substitution of \(s_p^2=pc+n\) give
\begin{align*}
 A_{j+1}&=(1+2pc/n)A_j+(2ps_p/n)B_j+4j(j+1)p^2/n^2,\\
 B_{j+1}&=(2cs_p/n)A_j+(1+2pc/n)B_j+4j(j+1)ps_p/n^2.
\end{align*}
As \(A_0=B_0=A_1=B_1=0\) in this recurrence, on input (i)
the denominators divide \(N^j\), also for a possible shift to
\(j=j_p+1\le K+1\). On (ii) only indices zero and one will occur,
even after a shift. Consequently
\begin{equation}\label{eq:row}
 Z_1=W'+(2jc/n)(jpW'+s_pX')+c^2\res_p,\qquad
                  \res_p=A_jW'+B_jX'
\end{equation}
gives an explicit remainder of controlled denominator whenever
\(W',X'\) have controlled denominators.
There is no estimate on the absolute size of \(\res_p\) here.
This distinction permits large \(j\) without multiplying the
height cost at every matrix step.

\run{The regular starting pair}
Suppose \(W'=\epsilon c+\sigma s_p\),
\(X'=\epsilon s_p+\sigma p\) with \(\epsilon,\sigma=\pm1\).
We call this a regular pair. Substituting in \eqn{row} yields
\begin{equation}\label{eq:regrow}
 \begin{split}
 Z_1&=\sigma s_p+\epsilon(2j+1)c+
                 (2\sigma c/n)j(j+1)p s_p+c^2\res_p^{\,*},\\
 \res_p^{\,*}&=\res_p+2\epsilon j(j+1)p/n .
 \end{split}
\end{equation}
The added term in the remainder comes from \(jp\epsilon c\) and
\(\epsilon s_p^2=\epsilon(pc+n)\). It is retained even at \(j=1\).
In \eqn{row} and \eqn{regrow} we always use the starting pair and
the index currently specified, including after any change of signs.

\step{triple}{Dujella's triple identities}
We use the triple construction of \cite[Lemma 3]{size},
also \cite[Lemma 3.8.1 and \S5.2.4]{book}. The order of the signs in
the square roots matters below. For compatible positive entries \(p,c,u\), possibly with repetitions,
use nonnegative roots \(s_p,Y,V\) on \(pc,pu,cu\) after adding \(n\).
All uses below have controlled denominators for entries and roots.
Define
\[
 F(p)=n(p+c+u)+2pcu,\quad e=e(p,c,u)=F(p)-2s_pYV,\quad
 k=s_pY-pV .
\]
We will use the following identities with several choices of the distinguished entry.
\begin{align}
  k^2&=n^2+p e,\qquad 2(k/n)V=c+u-p-e/n,\label{eq:k}\\
  e(2F(p)-e)&=n^2\big((c-p-u)^2-4(pu+n)\big).\label{eq:triple}
\end{align}
The square in \eqn{k} uses \(k=s_pY-pV\), the negative of one
choice of root in \cite[Lemma 3]{size}. Multiply \(k=s_pY-pV\) by \(2V\) and use \(2s_pYV=F(p)-e\) for the other identity. Formula \eqn{triple} is exactly
\cite[(5.21)]{book}, with \(\bar e=2F(p)-e\). Its bracket is
\(p^2+c^2+u^2-2pc-2pu-2cu-4n\), symmetric in the entries.
These are polynomial identities after clearing \(n\), valid also
for rational or repeated entries with the indicated roots.
The paragraph following (5.21) observes this generality for the product.

\run{A single largest weight}
If \(P=\wt p<C,\ U=\wt u<C,\ P+U>0\), then
\begin{equation}\label{eq:ewt}
                     e>0,\qquad \wt e=C-P-U .
\end{equation}
Indeed \(c^2\) dominates the bracket in \eqn{triple} and
\(2pcu\) dominates the linear terms in \(F(p)\). Thus
\(2F(p)-e=F(p)+2s_pYV\) is positive of weight \(P+C+U\).
Division proves the claim. In particular \(C-P-U\ge0\), since \(e\)
has controlled denominator from its definition.

\run{Two entries of weight \(C\)}
Suppose \(U=C,\ P\le C\). Rationalization gives
\[
             k=\frac{np(c+u-p)+n^2}{s_pY+pV}.
\]
The denominator is positive of weight \(P+C\) and the numerator
has upper weight \(P+C\). Thus \(k\) is small, using its original
difference for the denominator bound. If \(P>0\), then
\(pe=k^2-n^2\) and the controlled denominator of \(e\) force
\(e=0\), so \((k/n)^2=1\).

If \(P=0\), the same identity makes \(e\) small. Now \(p(c+u-p)\)
is positive and dominates \(N\), so \(k\) has the sign of \(n\).
By symmetry \(n^2+ce\) is a square, ruling out a negative \(e\)
of controlled denominator. Thus in this case \(e\ge0\) and \(k/n\ge1\).

\step{translate}{The quadratic for two top labels}
Continue with \(U=C\). For any signed \(W'=\pm V\), eliminating
\(u=((W')^2-n)/c\) in \eqn{k} gives
\begin{equation}\label{eq:quad}
 (W')^2-2vcW'+c^2+T_p c-n=0,\qquad
 v=\sgn(W')\,k/n,\quad T_p=-p-e/n .
\end{equation}

\run{When \(P=0\)}
Both \(v,T_p\) are small. A solution cannot be \(W'=h c+i\)
with small rational \(h,i\). Substituting produces a polynomial
of degree at most two with small coefficients and root \(c\).
Its constant term would have to vanish, giving \(i^2=n\).

Suppose \(W'\) and \(W'+hc\) satisfy equations of the form
\eqn{quad} with small data \((v,T_1),(v',T_2)\) and small \(h\).
Subtracting and dividing by \(c\) gives
\[
  2(h-v'+v)W'+(h^2-2v'h)c+T_2-T_1=0 .
\]
If the coefficient of \(W'\) were nonzero, division by that small
coefficient would give the forbidden affine expression.
Then both remaining coefficients vanish by weight. Therefore
\begin{equation}\label{eq:translation}
           h=0\ \text{or}\ h=-2v,\qquad (v')^2=v^2,\quad T_2=T_1 .
\end{equation}
We will also use, for any \(P\), that \(s_p\ne h c\) for small
rational \(h\). Otherwise \(h^2c-p=n/c\), a nonzero number with
controlled denominator on the left and strictly negative weight
on the right.

\run{When \(P>0\) on a boundary}
Take \(u=u_p\), \(Y=|X_p|\), \(V=|W_p|\). We have \(U=C\), so
\(e=0\). By \eqn{triple}, with \(u\) isolated inside the square,
\(u=p+c+2\tau s_p\) for some \(\tau=\pm1\).
Also \(p<s_p<c\), since \(p(c-p)\) and \(c(c-p)\) dominate \(N\).
Here \(c-p>0\) has controlled denominator even if the labels agree.
It follows by squaring and using the signs from \sect{boundary} that
\begin{equation}\label{eq:reg}
          (W_p,X_p)=\epsilon_p(c+\tau s_p,s_p+\tau p).
\end{equation}
Thus \eqn{regrow} applies with \(\epsilon=\epsilon_p\),
\(\sigma=\epsilon_p\tau\). For any \(P\) we also have \(s_p<c\)
from \(c(c-p)>N\).

\section[The local gap]{Excluding boundaries and proving the cubic gap}\label{local}
\step{double}{Two boundaries with positive lower labels}
Suppose both sides are boundaries. Write
\[
    m=j_a,\quad \ell=j_b,\quad M=m(m+1),\quad J=\ell(\ell+1).
\]
Since both first coordinates have weight \(C\), the difference
quotient in \sect{reduction} gives
\begin{equation}\label{eq:trans}
                   W_a=W_b+h c,\qquad h\ \text{small}.
\end{equation}
Suppose first \(0<A\le B\). Here \eqn{bookgap} gives \(m,\ell\ge1\). Both pairs have form \eqn{reg}.
If \(B<C\), the two signed roots on \(s,t\) in the first
coordinates differ by a small multiple of \(c\), by \eqn{trans}.
Both have weight below \(C\), so they coincide, contrary to \(s<t\).

\run{The case \(B=C\)}
For the triple \(a,b,c\) we have \(e(a,b,c)=0\) by \sect{triple}.
Then \(c=a+b+2r\), since \(2r>a\) excludes the minus sign.
Here \(4r^2=4ab+4n>a^2\) by \(A>0\). Consequently
\[
            s=a+r,\quad t=b+r,\quad s+t=c,\quad b=c+a-2s .
\]
The coefficients of \(s,t\) in \(W_a,W_b\) have opposite signs.
Otherwise \(s-t=2s-c\) is a small multiple of \(c\), excluded in
\sect{translate}. Call the coefficients \(\sigma,-\sigma\).
Subtract \eqn{regrow} on the two sides, divide by \(c\) and use
\(bt+as-2n=c(c+3a-3s)\), obtained by substituting \(t=c-s\).
With
\[
 \begin{split}
   I&=\sigma+\epsilon_a(2m+1)-\epsilon_b(2\ell+1)+4\sigma J,\\
   F_1&=I+2\sigma(M-J)as/n ,
 \end{split}
\]
we get the exact quotient
\begin{equation}\label{eq:q1}
 \frac{F_1}{c}=-(\res_a^{\,*}-\res_b^{\,*})
                         -2\sigma J(c+3a-3s)/n .
\end{equation}
In this calculation \(as+bt\) occurs with coefficient
\(2\sigma J/n\) after division by \(c\), leaving the constant
\(4\sigma J\) in \(I\). The integer \(I\) is odd. If \(m=\ell\), this would give a
nonzero \(I/c\) of controlled denominator and negative weight.
Otherwise \(A<C\) by \eqn{boundary}. Using \(s^2=ac+n\) gives
\[
 \frac{Is+2\sigma(M-J)a}{c}
         =sF_1/c-2\sigma(M-J)a^2/n .
\]
The right side controls the denominator by \eqn{q1}. The numerator
has weight \((A+C)/2\), strictly between \(A\) and \(C\).
This is again impossible.

\step{doublezero}{Two boundaries with a zero lower label}
Let \(A=0\) and keep the notation of \sect{double}.

\run{If \(B=0\)} Apply the translation rule \eqn{translation} to
\eqn{trans}, using the triples \(a,c,u_a\) and \(b,c,u_b\).
We obtain \(k_a^2=k_b^2=k^2\) and \(T_a=T_b\).
Substitution of \(T_p=-p+(n^2-k^2)/(pn)\) and cancellation of
\(b-a\ne0\) give
\[
                         k^2=n(ab+n)=nr^2.
\]
Thus \(k=r=0\), contrary to \(k_a/n\ge1\).

\run{If \(0<B<C\)} By \eqn{reg} and \eqn{trans} write
\(W_a=h'c+\sigma t\) with small \(h'\). Its quadratic
\eqn{quad}, after using \(t^2=bc+n\) and dividing by \(c\), becomes
\[
 ((h')^2-2v_a h'+1)c+2\sigma(h'-v_a)t+b+T_a=0 .
\]
The weights \(C,(B+C)/2,B,0\) strictly decrease. After discarding
any zero coefficients a unique leading term remains, since the
coefficient of \(b\) is one.

\run{If \(B=C\), one starting pair can be shifted}
We have \(m=2\ell\) by \eqn{boundary}, hence \(\epsilon_a=1\).
Put \(\eta=\epsilon_b\), \(W_b=\eta c+\sigma t\), \(k=sr-at\).
For \(a,b,c\) equations \eqn{k} yield
\begin{equation}\label{eq:origk}
 k\ \text{small},\quad k/n\ge1,\qquad
          2kt=n(b+c-a)+(n^2-k^2)/a .
\end{equation}
Both \(\sigma t\) and \(W_a\) satisfy \eqn{quad} for the entry \(a\),
with \(u=b,u_a\) respectively. By \eqn{trans} their difference is a
small multiple of \(c\). Apply \eqn{translation} starting at \(\sigma t\).
It gives \(W_a=\sigma t\) or \(W_a=\sigma(t-2ck/n)\).

\phantomsection\label{seedshift}
Here \(\epsilon_a=\delta^{2\ell}=1\), so \(W_a,X_a>0\).
Also \(r>0,\ t<c,\ k/n\ge1\), and hence \(t-2ck/n<0\).
\run{Starting pairs}
In \(W_a=\sigma t\) positivity gives \(\sigma=1\).
Then \(u_a=b\) and \(X_a^2=ab+n=r^2\), so \(X_a=r\).
No shift occurs.

In \(W_a=\sigma(t-2ck/n)\) positivity gives \(\sigma=-1\).
Direct multiplication gives
\[
 M_a\binom{-t}{r}=\binom{-t+2ck/n}{Y},\qquad
 sY=k(1+2ac/n)-at .
\]
Indeed \(sr=k+at,\ s^2=ac+n\). Since \(2ac(k/n)-at>ac\)
and \(ac\) dominates \(|k|\), we get \(Y>0\).
The starting pair satisfies
\(at^2-cr^2=n(a-c)\). Invariance therefore gives \(Y^2=X_a^2\),
and positivity gives \(Y=X_a\). It follows that
\(M_a^{m+1}(-t,r)^{\rm t}=(z,x_a)^{\rm t}\).

\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
\(\sigma\)& Starting pair & Forward index \(j\)&
 Sign of \(\sigma t+\sqrt{c/a}\,r\)&\(2\sigma J-j\)\\
\midrule
 \(+1\)&\((t,r)\)&\(2\ell\)&\(1\)&\(2\ell^2\)\\
 \(-1\)&\((-t,r)\)&\(2\ell+1\)&\(\delta\)&\(-2\ell^2-4\ell-1\)\\
\bottomrule
\end{tabular}
\end{center}
In the second row, \((c/a)r^2-t^2=n(c/a-1)\) explains
the sign. Multiplying it by \(\delta^{2\ell+1}\) gives \(+1\),
as required. The \(b\) pair and its index are unchanged.

Thus \(j=2\ell+(1-\sigma)/2\le K+1\) on the original input.
In the auxiliary lemma \(2\ell=m\le1\), so \(\ell=0\) and
\(j\in\{0,1\}\). The remainders of \eqn{row} therefore
have exactly the denominator bounds used below.

\phantomsection\label{shifted}
For \(A=0,B=C\), the two expressions for the same \(z\) are
\begin{align*}
 z&=\sigma t+(2c/n)(\sigma j^2at+j(k+at))+c^2\res_a,\\
 z&=\sigma t+\eta(2\ell+1)c+(2\sigma c/n)Jbt+c^2\res_b^{\,*}.
\end{align*}
These follow from \eqn{row} on \((\sigma t,r)\), \(sr=k+at\)
and \eqn{regrow} on the \(b\) side. Set
\[
  B_*=\sigma Jb-(\sigma j^2+j)a,\qquad
  F_2=B_*+\big(\eta(2\ell+1)/2-jk/n\big)t .
\]
Multiply the second expression minus the first by \(t/(2c)\).
Since \(t^2=bc+n\), this gives
\begin{equation}\label{eq:q2}
       \frac{F_2}{c}=-bB_*/n-t(\res_b^{\,*}-\res_a)/2 .
\end{equation}
The quotient has controlled denominator by this formula. Since
\(F_2\) has upper weight \(C\), the quotient is small.

Solve \eqn{origk} for
\(b=2kt/n-c+a-(n^2-k^2)/(an)\). After substitution the coefficient
of \(t\) in \(F_2\) is
\[
               \eta(2\ell+1)/2+(2\sigma J-j)k/n .
\]
For \(\ell\ge1\) the last summand has modulus at least
\(2\ell^2>\ell+1/2\), since for \(\sigma=1\) we have
\(2J-j=2\ell^2\) and for \(\sigma=-1\) its absolute index factor
is \(2J+2\ell+1\). For \(\ell=0\) the coefficient is \(1/2\) or
\(1/2-k/n\). Thus it is nonzero and small. Solving for \(t\)
expresses it as an affine function of \(c\) with small rational
coefficients, contrary to \eqn{quad} at \(a\). This finishes the
case of two boundaries.

\step{single}{Normalizing a single boundary}
Let \(p\) denote the boundary entry and \(q\) the other one.
In this case use
\[
  P=\wt p,\quad Q=\wt q,\quad
  s^2=pc+n,\quad t^2=qc+n,\quad r^2=pq+n,\qquad
  m=j_p,\quad\ell=j_q .
\]
Here \(p\) can be either \(a\) or \(b\). Both indices are positive
since \(D=C\) would make both sides boundaries.

If \(P=C\), then \(0<Q<C\). Indeed \(D=C+4mC\) and either endpoint
\(Q=0,C\) also gives a boundary at \(q\). As in \sect{double},
\(s+t=c\) since \(e(p,q,c)=0\) and \(2r\) exceeds the smaller entry.
Hence \(W_p=\epsilon_p c+\sigma s\) differs from \(-\sigma t\) by an
integer multiple of \(c\). Since \((W_p-W_q)/c\) has controlled
denominator, \(t\) has weight below \(C\), and \eqn{away} holds,
we get \(W_q=-\sigma t\). Thus \(u_q=q\), \(X_q^2=q^2+n\),
excluded in \sect{reduction} since \(Q>0\). Assume \(P<C\) from now on.

\run{Common change of sign}
Keep \(W_i,X_i,z\) for the original coordinates and put
\(\widehat W_i=\epsilon_pW_i,\ \widehat X_i=\epsilon_pX_i,\ 
\widehat z=\epsilon_p z\) for \(i=p,q\).
We claim the normalized pairs are
\begin{equation}\label{eq:seeds}
             (\widehat W_p,\widehat X_p)=(c+\tau s,s+\tau p),\qquad
             (\widehat W_q,\widehat X_q)=(\tau s,\lambda r),
                  \quad \tau,\lambda=\pm1.
\end{equation}
For \(P>0\) use \eqn{reg} and the controlled denominator of
\((W_p-W_q)/c\). Both \(s/c\) and \(W_q/c\) are exponentially small,
so \(W_q=\epsilon_p\tau s\). This forces \(u_q=p\) and \(X_q^2=r^2\).

For \(P=0\), before changing signs, write \(W_p=h c+W_q\) with small
\(h\), as follows from the same quotient and the size bounds.
Equation \eqn{quad} becomes
\[
     (h^2-2vh+1)c^2+2(h-v)cW_q+W_q^2+T_pc-n=0 .
\]
By \eqn{away}, division by \(c^2\) forces the small rational coefficient
\(h^2-2vh+1\) to vanish. Next divide by \(cW_q\). The bounds on
both \(|W_q|/c\) and \(1/|W_q|\) force \(h=v\).
Thus \(h^2=1\) and \(h=\epsilon_p\) by the sign of \(W_p\).
We obtain \(k^2=n^2\), \(e=0\), \(T_p=-p\), \(W_q^2=pc+n\).
Writing \(\epsilon_p W_q=\tau s\) gives
\(u_p=c+p+2\tau s\) and \(X_p^2=(s+\tau p)^2\). Since \(s>p\)
by \(P<C\), the signs give \eqn{seeds}. A zero \(r\) permits
either sign for its coefficient.

\phantomsection\label{qsign}
The two forward rows produce \(\widehat z=\epsilon_p z\). They use
the original \(m,\ell\). Since \(P<C\) we have \(s>p\), so the
first two hatted coordinates are positive. If \(n>0\) then
\(\epsilon_p=1\) and \(X_q>0\), hence \(\lambda=1\). If \(n<0\),
\(\sgn W_q=(-1)^\ell\) and \(\tau=(-1)^{m+\ell}\).
No assumption on the sign of \(X_q\) is needed in this case.
For \(r=0\) set \(\lambda=1\), since either sign gives the same row.

\run{The third quotient}
Write \(E=e(p,q,c)/n\), \(L_1=2m+1\), \(M=m(m+1)\).
Here \(L_1\) is an index, distinct from \(L=\log(100N)\).
The regular row \eqn{regrow} on the \(p\) side has
\(\epsilon=1,\ \sigma=\tau\). On the \(q\) side use \eqn{row}
with the other hatted coordinates. Thus
\[
\begin{aligned}
 \widehat z&=\tau s+c\left(L_1+\frac{2\tau Mps}{n}\right)
                        +c^2\res_p^*,\\
 \widehat z&=\tau s+\frac{2\ell c}{n}
                    \big(\tau\ell qs+\lambda rt\big)+c^2\res_q .
\end{aligned}
\]
In both formulas remainders are evaluated on the hatted pairs.
In particular \(\res_p^*\) includes \(2m(m+1)p/n\).

\phantomsection\label{linear}
Subtract the two rows in the order \(p,q\) and divide by \(2c/n\).
The result is
\[
  0=nL_1/2+\tau(Mp-\ell^2 q)s-\lambda\ell rt+
                                (nc/2)(\res_p^{\,*}-\res_q).
\]
Multiply by \(2s/n\) and use
\(2rst=2pqc+n(p+q+c-E)\). Put
\[
 T_*=2\tau\ell^2+\lambda\ell,\qquad
 F_3=L_1s+(2\tau M-\lambda\ell)p-T_*q+\lambda\ell E .
\]
Then \(\kappa_3=F_3/c\) has controlled denominator, explicitly
\begin{equation}\label{eq:q3}
  -\kappa_3=s(\res_p^{\,*}-\res_q)
             +2\tau(Mp-\ell^2 q)p/n-\lambda\ell(1+2pq/n).
\end{equation}

\run{When \(Q=C\)}
Put \(k=sr-pt\) and \(\nu=k/n\). By \sect{triple},
\(E,\nu\) are small, \(\nu^2=1\) if \(P>0\), and \(\nu\ge1\)
if \(P=0\). Here \(\kappa_3\) is small as \(F_3\) has upper weight \(C\).
Since \(T_*\ne0\),
\[
 q=h_1c+i s+j_0,\qquad
 h_1=-\kappa_3/T_*,\quad i=L_1/T_*,\quad
 j_0=((2\tau M-\lambda\ell)p+\lambda\ell E)/T_* .
\]
The coefficients \(h_1,i\) are small, \(i\ne0\), and \(j_0\) has
upper weight \(P\). Substitute in \(4\nu^2(qc+n)=(q+c-p-E)^2\),
which is \eqn{k} squared. The two leading terms of the difference are
\[
 [4\nu^2h_1-(1+h_1)^2]c^2+
 i[4\nu^2-2(1+h_1)]cs .
\]
The rest has upper weight \(P+C\). Since \(2C>C+(P+C)/2>P+C\),
both coefficients vanish. Hence \(4\nu^2=2(1+h_1)\) and \(h_1^2=1\).
Since \(\nu\ne0\) in both cases above, \(h_1=1\) and \(\nu^2=1\).
Thus \(k^2=n^2+p e\) gives \(E=0\), and \eqn{triple} with \(q<c\)
gives \(q=c+p-2s\).
But \(i+2=(L_1+2T_*)/T_*\ne0\) since \(L_1\) is odd. Hence
\((i+2)s=p-j_0\) is impossible by weights.

\step{chi}{\texorpdfstring{A short obstruction when \(P>0\)}{A short obstruction for positive P}}
Assume \(Q<C\). The single-boundary condition implies \(P+Q>0\).
By \eqn{ewt}, \(\wt E=C-P-Q<C\), so \eqn{q3} forces \(F_3=0\).
With \(\rho=\tau\lambda\) this gives
\begin{equation}\label{eq:linear}
 E=Hq-fs-gp,\qquad
 H=1+2\rho\ell,\quad f=\frac{L_1}{\lambda\ell},\quad
 g=\frac{2\rho M}{\ell}-1 .
\end{equation}
Here \(Hf\ne0\). Put \(S=(P+C)/2>P\), \(U_0=C-P-Q\ge0\).
Since \(Q+U_0=2S-2P\), the larger of \(Q,U_0\) cannot exceed
\(S\), for otherwise it would occur only once in \eqn{linear}.
Nor can both be below \(S\). Thus
\(\max(Q,U_0)=S,\ \min(Q,U_0)=S-2P\ge0\).

Set \(v=qs-rt,\ h=s+2pv/n\). By \eqn{k} at \(q\),
\begin{equation}\label{eq:v}
 v^2=n^2+nqE,\qquad sh=p(q+E)-p^2+n .
\end{equation}
Indeed \(2vs/n=q-p-c+E\). Eliminating first \(q\), then \(E\),
gives two choices of \(\chi\),
\begin{equation}\label{eq:chi}
\begin{array}{c|l|l}
 \text{condition}&\chi&\chi s\\ \hline
 Q=S & h-pf/H &(1+1/H)pE+(g/H-1)p^2+n\\
 U_0=S & h+pf &(1+H)pq-(1+g)p^2+n .
\end{array}
\end{equation}
In the applicable row the right side has upper weight
\(\max(S-P,2P)\le S\). Hence \(\chi\) has upper weight zero
and is small by its defining expression. In both rows \(\chi=s+pR\)
with \(R=2v/n-f/H\) or \(2v/n+f\) of controlled denominator.
Consequently
\begin{equation}\label{eq:short}
             \frac{\chi^2-n}{p}=c+R(\chi+s).
\end{equation}
The right side controls the denominator without using \(1/p\).
On the left, \(\chi^2-n\) is small. It is nonzero since \(n\) is not a square in \(\Q\). For \(P>0\) the quotient would
therefore be nonzero of upper weight \(-P<0\), a contradiction.
This includes \(\chi=0\).

\step{positive}{\texorpdfstring{Determining the indices when \(P=0\)}{Determining the indices for zero P}}
We have \(Q=U_0=S=C/2\), so \(r>0\).
In \eqn{fwd} on the \(q\) side put \(B_\pm=s\pm\sqrt{c/q}\,r\).
The forward bracket is \(\tau B_+\) if \(\rho=1\), and \(\tau B_-\)
if \(\rho=-1\). The inverse bracket is the other one times \(\tau\).
Now \(B_+\) has weight \(C/2\) by positivity, while
\(B_+B_-=n(1-c/q)\) has weight \(C/2\), giving weight zero for \(B_-\).
The errors on (i) are at most \(4W,8W\), respectively.
On (ii) they are at most \(400Z\) by the root and entry estimates.
Since \(\ell\ge1\), the forward term dominates. Its weight is
\((3\ell+1)C/2\) or \(3\ell C/2\), respectively.
Since \(\wt z=(m+1)C\) by \eqn{boundary}, we have
\begin{equation}\label{eq:indices}
         L_1=3\ell\quad(\rho=1),\qquad
         L_1=3\ell-1\quad(\rho=-1).
\end{equation}
For \(\rho=-1\) the integer \(\ell\) is even, so \(H\ne-1\).

\step{exception}{A square of a linear polynomial}
We record the following argument also for the repeated case.
Assume \(P=0,\ Q=C/2>0\) and \(E=Hq-fs-gp\) with
\(H=1+2\rho\ell\ne-1,\ \rho=\pm1,\ \ell\ge1\) and small
\(\ell,f,g\). Here \(f=0\) is allowed.
By \eqn{v}, \(h=s+2pv/n\) is small from its denominator and
the upper weight \(C/2\) of \(sh\). Put \(D_0=p^2+n\).
Squaring the difference via \(qE=(v^2-n^2)/n\) gives
\begin{align}
 p^2(q-E)^2
    &=(sh+p^2-n)^2-n(h-s)^2+4np^2 \nonumber\\
    &=p^2(s+h)^2+(s^2-D_0)(h^2-D_0). \label{eq:disc}
\end{align}
Since \(p(q+E)=sh+p^2-n\) and \(E=Hq-fs-gp\), both \(q\)
and \(E\) are affine polynomials in \(s\) with small rational
coefficients. In particular
\[
 p(q-E)=\frac{(1-H)(sh+p^2-n)+2p(fs+gp)}{1+H}.
\]
Thus \eqn{disc} is a polynomial identity by \sect{rules}.
The discriminant in the variable \(s\) of its right side equals
\(4n(h^2-D_0)^2\). The left side is a square of an affine polynomial,
so \(h^2=p^2+n\) and \(q-E=\epsilon(s+h)\) identically for some
\(\epsilon=\pm1\).

Put \(u_0=\epsilon h/p\). Then \(2q=(h/p+\epsilon)s+p-n/p+\epsilon h\).
The constant coefficient in \(fs+gp=(H-1)q+\epsilon(s+h)\) gives
\(g=\rho\ell(2-u_0^2+u_0)+u_0\). Therefore
\begin{equation}\label{eq:key}
 \rho(g+1)=(1+u_0)(2\ell+\rho-\ell u_0)
 =\frac{(3\ell+\rho)^2-(2\ell u_0-\ell-\rho)^2}{4\ell}.
\end{equation}

\step{gap}{The cubic gap}
\run{Excluding the last boundary}
In \eqn{linear}, \(\rho(g+1)=2M/\ell=(L_1^2-1)/(2\ell)\).
If \(\rho=-1\), \eqn{indices} and \eqn{key} give
\(2(L_1^2-1)\le L_1^2\), impossible since \(L_1=2m+1\ge3\).
If \(\rho=1\), substitution of \(L_1=3\ell\) gives
\[
                       3(3\ell+1)(\ell-1)\le0 .
\]
Thus \(\ell=1\) and equality holds. This forces \(u_0=1\)
in \eqn{key}, hence \(h^2=p^2\), contradicting \(h^2=p^2+n\).
Hence neither
side is a boundary.

\run{An equal first coordinate}
Return to the order \(a<b<c<d\), with \(s,t\) again the roots for
\(a,c\) and \(b,c\). We have \(D>C\) and \(m=j_a,\ell=j_b\ge1\).
By \eqn{away} and the controlled denominator of \((W_a-W_b)/c\),
\[
                W_a=W_b=W_*,\qquad u_a=u_b=u>0.
\]
We have used no estimate for the precise weight of \(u\).

\statement{cubic}{Lemma 2 (cubic gap)} Every input of kind (i) or (ii) in
\sect{reduction} must satisfy \(D>3C\).

Indeed if \(D\le3C\) then both indices are one. Comparing the
exact first rows gives \(V=aW_*+sX_a=bW_*+tX_b\).
Squaring \(V-pW_*=s_pX_p\), and using \(W_*^2=cu+n\) and
\(X_p^2=pu+n\), gives
\[
  np^2-\big(2VW_*+n(c+u)\big)p+V^2-n^2=0,\qquad p=a,b .
\]
The product of the two distinct roots gives
\(V^2=n(ab+n)=nr^2\), hence \(V=r=0\).
Then \(ab=-n\) forces \(A=B=0\). The sum of the roots gives
\(a+b=c+u\), impossible since \(u>0\), \(C>0\).
This proves Lemma 2 and contradicts \(D\le3C\) in Lemma 1,
completing both proofs subject to the numerical checks.\qedmark

\section[The common entry]{The common entry and the end of the descent}\label{common}
\step{newlabel}{Assigning a label to the common entry}
We henceforth work on the original input. We need \(u\) with
entry log error at most \(50Z\), independently of the intermediate
computations in the boundary exclusions. Recall from \eqn{ufact} and
\eqn{Wlower} that \(u\ge e^{-2Z}\), \(|W_*|\ge e^{C/2-3Z}\).
Also \(0<u<c\) since \(|W_*|/c<e^{-\Delta/2}\).

\run{If \(A<C\)}
Take \(V_\pm\) for the \(a\) side as in \sect{boundary}. Both terms
have two-sided estimates with errors at most \(14Z\).
If \(V_+\ne V_-\), the larger term determines the weight of \(W_*\).
At a tie, \(2V_+=C-A\). If \(A>0\), this contradicts the preceding
lower bound on \(|W_*|\). If \(A=0\), that bound and the upper
estimates put the log of \(|W_*|\) within \(20Z\) of \(C/2\).
Consequently
\begin{equation}\label{eq:U}
 \wt W_*=\max(V_+,V_-),\quad
 U=\wt u=2\max(V_+,V_-)-C,\qquad 0\le U<C .
\end{equation}
The errors are at most \(20Z,50Z\), respectively, since
\(u=(W_*^2-n)/c\). Nonnegativity of \(U\) follows from
\(u\ge e^{-2Z}\) and separation. Strictness of \(U<C\) uses the
absence of a boundary.

\run{If \(A=C\)}
Now \(A=B=C\). The difference \(c-a\) may be small. For the triple
\(u,b,c\) take \(k\) at \(u\) as in \eqn{k}. In particular
\(k=|W_*X_b|-ut\) and \(k^2=n^2+u e(u,b,c)\). Rationalization gives
\[
  |k|\le \frac{Nu(b+c+u)+N^2}{ut}\le e^{6Z},
       \qquad t=\sqrt{bc+n}\ge e^{C-2Z}.
\]
Indeed \(b+c+u<3c\), \(u\ge e^{-2Z}\). The denominator of
\(e(u,b,c)\) divides \(N^{2K}\), using \(u,|X_b|,|W_*|\) in its
definition. If this \(e\ne0\), then
\(u=|k^2-n^2|/|e|\le e^{20Z}\), so take \(U=0\).
If \(e=0\), then \(u=b+c-2t\), as \(u<c\).
Also \(e(a,b,c)=0\) by \sect{triple}, so \(a=b+c-2t=u\).
This gives \(X_a^2=a^2+n\), excluded in \sect{reduction}.
Thus in this case too we have the promised error and \(0\le U<C\).

\run{Form of the new label}
When \eqn{U} applies, write \(m=j_a\). The two possible nonzero
expressions for \(U\) are
\[
            D-2m(A+C),\qquad 2m(A+C)-D-2A .
\]
In particular the large index occurs only linearly, and the new
label is an integral form in the original four labels.

\step{smaller}{The only application of Lemma 1}
Suppose \(u\) differs from \(a,b\). Sort \(a,b,u,c\). Its six roots
are \(r,s,t,|X_a|,|X_b|,|W_*|\). The entry denominators divide
\(N^{2K}\), and all root denominators divide \(N^K\).
The labels are the corresponding permutation of \(A,B,U,C\).
They remain ordered by the strict separation of unequal labels,
since all entry errors are at most \(50Z\).

Let \(R'=\max(B,U)\). If \(R'>0\) and \(C\le3R'\), the sorted tuple
would be an input of kind (ii) with third weight \(R'\) and largest
weight \(C\), contradicting Lemma 1. If \(R'=0\), we have
\(C>0\) already. Thus in the distinct case
\begin{equation}\label{eq:smaller}
                           C>3\max(B,U).
\end{equation}
The coefficient lengths required for this use of separation are
checked in \sect{ledger}. The argument excludes the smaller tuple under
the contrary assumption, so no inverse powers with new large indices
are required.

\run{A comparison valid also for repetitions}
For \(p=a,b\), use \(j=j_p,\ e_p=e(p,c,u)\) and
\(\lambda_p=\sgn(W_* X_p)\), fixing either sign throughout if \(X_p=0\).
Write \(\lambda=\lambda_a,\ \mu=\lambda_b\). Multiplying \eqn{row}
by \(W_*\) after subtracting \(W_*\) and dividing by \(c\) gives
\[
 \frac{W_*(z-W_*)}{c}
      =2j^2pW_*^2/n+2j s_p X_pW_*/n+cW_*\res_p .
\]
Use \(W_*^2=cu+n\) and
\(2s_p|X_pW_*|=2pcu+n(p+c+u)-e_p\). This yields the exact identity
\begin{align}
  \frac{W_*(z-W_*)}{c}&=Q_p+cD_p,\nonumber\\
  Q_p&=(2j^2+\lambda_pj)p+\lambda_pj(u-e_p/n),\label{eq:Q}\\
  D_p&=W_*\res_p+2j^2pu/n+\lambda_pj(1+2pu/n).\nonumber
\end{align}
If \(X_p=0\), then \(pu=-n\) and \(e_p/n=p+u-c\), so
\(Q_p=2j^2p+\lambda_p jc\) and \(D_p=W_*\res_p-2j^2-\lambda_p j\).
The two terms depending on \(\lambda_p\) cancel in \(Q_p+cD_p\).
With the signs fixed, subtraction gives
\begin{equation}\label{eq:q4}
                  \kappa=(Q_a-Q_b)/c=D_b-D_a.
\end{equation}

\step{distinct}{Three cases for a distinct entry}
Suppose \(u\ne a,b\), so \eqn{smaller} holds. We treat three cases.

\run{If \(A+U>0\)}
For \(p=a,b\), \eqn{ewt} and \eqn{smaller} imply
\[
           R'<C-P-U=\wt e_p<C .
\]
Hence \(\kappa=0\) in \eqn{q4}. If \(A<B\), only \(e_a\) has largest
weight in \(Q_a-Q_b\), impossible. If \(A=B\), the least indices
coincide, \(m=\ell\). Since both \(e_a,e_b>0\), opposite signs of
\(\lambda,\mu\) would make their contributions reinforce each other
and dominate all lower terms. Thus \(\lambda=\mu\), and \eqn{Q} gives
\[
                 e_b-e_a=n(2\lambda m+1)(b-a).
\]
Subtract \eqn{triple} at \(a\) from that at \(b\), using the same
\(c,u\). The right side changes by \(n^2(b-a)(a+b-2(c+u))\).
Since \(F(b)-F(a)=(n+2cu)(b-a)\), substitution and cancellation of
\(b-a\ne0\) give the identity
\begin{equation}\label{eq:secant}
 \begin{split}
 n(2\lambda m+1)(2F(b)-e_b-e_a)
      &=n^2(a+b-2(c+u))\\
      &\quad-2(n+2cu)e_a .
 \end{split}
\end{equation}
The left side has weight \(B+C+U\), as both \(e\)'s have weight
below \(C\) and \(B+U>0\). The last term has weight \(2C-A>C\)
and dominates the right side. But \(C>A+B+U\) by \eqn{smaller}.
This contradiction uses no lower estimate for \(b-a\).

\run{If \(A=U=0<B\)}
By \eqn{ewt}, \eqn{Q} and \eqn{smaller}, \(\wt Q_b=C-B>B\).
For \(Q_a\) an upper weight is \(C\) by the defining sum for \(e_a\).
Thus \(\kappa\) is small. Expanding \(Q_a\) gives
\begin{equation}\label{eq:onerad}
 \begin{gathered}
 Q_b=Ic+J+G\sqrt{(ac+n)(uc+n)},\\
 I=-\lambda m(1+2au/n)-\kappa,\qquad
 J=2m^2a,\qquad G=2\lambda m|X_a|/n .
 \end{gathered}
\end{equation}
All coefficients \(I,J,G\) are small, even if \(X_a=0\).

\phantomsection\label{radicals}
Squaring \eqn{onerad} after moving \(Ic+J\) to the left gives
\[
 \begin{split}
 0={}&(I^2-G^2au)c^2-2IcQ_b+Q_b^2\\
   &+(2IJ-G^2n(a+u))c-2JQ_b+J^2-G^2n^2 .
 \end{split}
\]
The term of weight \(2C\) forces \(I^2=G^2au\).
If \(I\ne0\), the term \(-2IcQ_b\) of weight \(2C-B\) dominates
the others, whose weights are at most \(\max(2C-2B,C)\).
If \(I=0\), then \(G=0\) and \(Q_b=J\) is small. Both are impossible.

\run{If \(A=B=U=0\)}
Again \(\kappa\) is small. For \(p=a,b\) and \(j=j_p\) put
\[
 \begin{split}
 R_p(Y)&=(pY+n)(uY+n),\qquad G_p=2\lambda_p j|X_p|/n,\\
 I_p(Y)&=2j^2p-\lambda_p j(1+2pu/n)Y,\quad
 I_1(Y)=I_a(Y)-I_b(Y)-\kappa Y .
 \end{split}
\]
The expanded equation \eqn{q4} is
\[
                 I_1(c)+G_a\sqrt{R_a(c)}-G_b\sqrt{R_b(c)}=0 .
\]
Multiplying the four choices of signs gives a polynomial vanishing at
\(c\), namely
\begin{equation}\label{eq:rad}
          (I_1^2-G_a^2R_a-G_b^2R_b)^2-4G_a^2G_b^2R_aR_b .
\end{equation}
Its degree is at most four, with small rational coefficients.
It vanishes identically by the polynomial comparison in \sect{rules}.

For distinct \(a,b,u\), \(R_aR_b\) has simple zeros at \(-n/a,-n/b\).
It cannot be a square in \(\Q(Y)\), since orders of a square are
even. Thus \eqn{rad} forces \(G_aG_b=0\). If only one coefficient
is zero the other would make its individual \(R_p\) a square, again
impossible. Both cannot be zero since \(au+n=bu+n=0\) contradicts
\(a\ne b\) and \(u>0\). This finishes the distinct case.

\step{repsign}{Repetition with both lower labels zero}
When \(u=p\), \(X_p^2=p^2+n\) implies \(P=0\) by \sect{reduction}.
Thus either \(A=B=0\) or \(u=a,\ A=0<B\).
No use of \eqn{smaller} is permitted in these cases.

Keep the signs \(\lambda=\lambda_a,\ \mu=\lambda_b\) fixed as in
\eqn{Q}. When \(X_p=0\), changing the chosen sign would change
\(Q_p\) and \(D_p\) separately and could change \(\kappa\) in
\eqn{q4}. The argument below works for either fixed choice.

If \(n<0\), the common first coordinate \(W_*\ne0\) has sign
\((-1)^m=(-1)^\ell\) by \sect{boundary}.
This gives no fixed sign for a nonzero second coordinate.
If \(n>0\), both second coordinates are positive. In that case
\(\lambda=\mu=\sgn W_*\) before any further conclusion.

\run{The case \(A=B=U=0\)}
The polynomial identity \eqn{rad} is unchanged. For \(u=a\) the
factor \(R_a=(aY+n)^2\) is a square and \(R_b\) has simple zeros
at \(-n/b,-n/a\). If \(G_aG_b\ne0\) the identity would make
\(R_aR_b\) a square. Thus \(G_aG_b=0\). If only \(G_a\) vanishes,
the identity would make \(R_b\) a square. Hence \(G_b=0\).
Since \(\ell>0\), this gives \(X_b=0\), that is \(ab=-n\).
But then \(X_a^2=a^2+n=a(a-b)<0\), impossible.

For \(u=b\) the same reasoning with \(R_b\) square gives
\(G_a=0\), \(X_a=0\) and again \(ab=-n\). Now
\[
 W_*=\pm t,\qquad 0<w_b=|X_b|=\sqrt{b(b-a)}<b\le e^W.
\]
The root is an integer because its square is integral and the
root is rational. We have \(m=\ell\ge2\) by \(A=B=0\) and
the cubic gap. Here \(\mu\) is forced by the signs of \(W_*,X_b\),
while \(\lambda\) will disappear.

In the \(b\) row \(tX_b/W_*=\mu w_b\) for either sign of \(W_*\).
The \(a\) row loses its second summand because \(X_a=0\).
This gives the sign in \eqn{high}.

\phantomsection\label{high}
Write the first row of \(M_p^j\) as
\((P_j(v),\,2cs_p U_j(v)/n)\), \(v=pc/n\). By the trace and determinant
of the matrix both polynomials satisfy
\[
      R_{j+1}=2(1+2v)R_j-R_{j-1},
\]
with initial pairs \((1,1+2v)\), \((0,1)\) respectively. Divide the
two first-coordinate expressions for \(z\) by \(W_*\) to get
\begin{equation}\label{eq:high}
 P_m(ac/n)-P_m(bc/n)=(2c/n)\mu w_b U_m(bc/n).
\end{equation}
Define \(\widetilde P_{i,p}(Y)=n^i P_i(pY/n)\),
\(\widetilde U_{i,p}(Y)=n^{i-1}U_i(pY/n)\), with
\(\widetilde U_{0,p}=0\). Both are integral polynomials by the
recurrence \(R_{i+1}=2(n+2pY)R_i-n^2R_{i-1}\).
For \(B_0=10e^W\), their coefficient sums for \(i\ge1\) are at
most \(B_0^i,B_0^{i-1}\). The initial values give the claim and
\(6e^W/B_0+e^{2W}/B_0^2<1\) gives the induction.

Thus \(\widetilde P_{m,a}-\widetilde P_{m,b}
   -2\mu w_bY\,\widetilde U_{m,b}\) vanishes at \(c\) and has
coefficient sum below \(3B_0^m\le e^{2Z}<c\), since \(m\le K\),
\(K\ge2,\ W\ge\log100\). If nonzero, its lowest nonzero coefficient
would be divisible by the integer \(c\), impossible.

The recurrence gives \(P_j(0)=1,\ U_j(0)=j,\ P'_j(0)=2j^2\)
by induction, with leading coefficients \(2\cdot4^{j-1},4^{j-1}\)
in degrees \(j,j-1\) for \(j\ge1\). Comparing linear and leading
coefficients in \eqn{high} as a polynomial identity gives
\[
     \mu w_b=m(a-b),\qquad a^m-b^m=\mu w_b b^{m-1}.
\]
It follows that \(\sum_{i=0}^{m-1}(a/b)^i=m\), contrary to \(0<a/b<1\).

\step{repeat}{Repetition with only the first label zero}
It remains to consider \(u=a,\ A=0<B\). Write
\(w=|X_a|=\sqrt{a^2+n}\) and \(E=e(a,b,c)/n\). The number \(w\)
is an integer of small height, \(|W_*|=s\) and \(|X_b|=r\).
Since \(sX_aW_*=\lambda w(ac+n)\), the unreduced row in
\sect{smaller} reads on the \(a\) side
\[
  W_*(z-W_*)/c=Q'_a+cD'_a,\quad
  Q'_a=2m^2a+2\lambda mw,\quad
  D'_a=W_*\res_a+(a/n)Q'_a .
\]
Thus
\begin{equation}\label{eq:repeat}
 \frac{2m^2a+2\lambda mw-(2\ell^2+\mu\ell)b-\mu\ell(a-E)}{c}
             = D_b-D'_a .
\end{equation}
If \(B=C\), both \(E\) and \(k=sr-at\ne0\) are small by \sect{triple}.
The quotient is small by the numerator's upper weight.
Since \(2\ell^2+\mu\ell\ne0\), solving expresses \(b\) as an affine
function of \(c\) with small coefficients. Now \eqn{origk} gives
the same for \(t\), contrary to \eqn{quad}.

\run{If \(B<C\)}
By \eqn{ewt}, \(\wt E=C-B<C\), so the numerator in \eqn{repeat}
vanishes. The only terms of positive weight are
\(-(2\ell^2+\mu\ell)b\) and \(\mu\ell E\). Their weights
\(B\) and \(C-B\) coincide, giving \(C=2B\).
The first is negative because \(\ell\ge1\). Hence \(\mu E>0\).
As \(e(a,b,c)>0\), this means \(\mu=\sgn n\). Explicitly
\[
 E=(1+2\mu\ell)b-ga,\qquad
                   g+1=2\mu m(m+\lambda w/a)/\ell .
\]
In \eqn{fwd} on the \(a\) side both brackets have upper weight \(C/2\),
using \(w\le a+\sqrt N\). Their product \(n(1-c/a)\) has weight \(C\).
Thus each has weight \(C/2\), with error at most \(10W\), including
\(w=0\). The forward term dominates and gives
\((C+D)/2=mC+C/2\), so \(D=2mC\) and \(m\ge2\). The error after
the power is at most \((4m+10)W\).

\phantomsection\label{cost}
\run{Matching indices}
Here \(A=0<B<C,\ C=2B\), and \(|W_*|=s\).
Write \(\epsilon=\sgn W_*\). Since \(A+B>0\) we have
\(r>0\), so the \(b\) pair is \(\epsilon(s,\mu r)\).
Use the bracket calculation in \sect{positive} with
\(p=a,q=b,\rho=\mu\), leaving the common sign \(\epsilon\)
outside both terms. The forward weights and their consequences are
\[
\begin{array}{ccll}
\toprule
\mu &\text{Forward bracket}&\text{Weight of }z &\text{Index relation}\\
\midrule
+1 &\epsilon B_+ &(3\ell+1)C/2 &2m=3\ell\\
-1 &\epsilon B_- &3\ell C/2 &2m=3\ell-1\\
\bottomrule
\end{array}
\]
Indeed \(\wt z=(2m+1)C/2\) by the \(a\) row.
For \(\mu=-1\), \(\ell=1\) is excluded by \(m\ge2\).
Consequently \(H=1+2\mu\ell\ne-1\).
Apply \eqn{key} with \(p=a,q=b,v=bs-rt,\rho=\mu,f=0\).
The number \(g\) is small since \(a\) is nonzero of weight zero.
Using the formula for \(g+1\) gives
\[
                  8m(m+\lambda w/a)\le(3\ell+\mu)^2 .
\]

\run{Positive shift}
We already know \(\mu=\sgn n=1\). Since \(X_b>0\),
this gives \(W_*>0\), and \(X_a>0\) now forces \(\lambda=1\).
But \(8m^2=18\ell^2>(3\ell+1)^2\) for \(\ell\ge1\).

\run{Negative shift}
Now \(\mu=-1\) and \(0\le w/a<1\). For either sign of
\(\lambda\), including either convention when \(w=0\), we have
\[
  8m(m+\lambda w/a)>8m(m-1)\ge4m^2=(3\ell-1)^2 .
\]
This finishes the descent subject to the arithmetic verification
in \sect{ledger}.

\section[Numerical allowances]{Verification of the numerical allowances}\label{ledger}
\phantomsection\label{forms}
We check the coefficient condition in \eqn{sep} and in Lemma 1.
Here length is Euclidean length in the original four labels.
Only weights used for dominance, signs of weights and equality
comparisons need this check. Exact rational operations have no
such condition.

\run{Unbounded indices}
For the original labels the forms
\[
 V_+=(C+D)/2-j(P+C),\qquad V_-=C-P-V_+
\]
have length at most \(2K+3\). Thus the extra label \(U\), equal to
zero or \(2V_\pm-C\), is integral of length at most
\(4K+7\le8K\). The other long comparisons are the cutoff
\(D-C-2j(P+C)\) and the two terms in \eqn{fwd}. In the latter
the bracket weights are \(0,C/2\) before multiplication by
the power, or the weights \(V_\pm\) are used directly for the inverse.
The length on either side is at most \(8K+8\).
The shifted index is used only in an exact row.
For Lemma 1 the current labels have length at most \(8K\)
and the actual inverse indices are zero or one.

\run{All bounded comparisons}
The table lists the forms before subtraction. Write \(P,Q,U\)
for any of the current entry labels. In this table a root weight
is half the sum of its labels. The right column bounds the sum
of absolute coefficients on either side in current labels.
\begin{center}\small
\begin{tabular}{@{}p{.225\linewidth}p{.63\linewidth}r@{}}
\toprule
Use&Forms or terms compared&Bound\\
\midrule
Entry, root, gap&Order, \(P+Q,\ (P+Q)/2,\ C/2,\ 3\max(B,U)\)&4\\
Auxiliary powers&\(V_\pm\), cutoff, \(2V_\pm-C,\ P+C\) with \(j\le1\)&12\\
Triple&\(P+C+U,\ 2C,\ C-P-U,\ P+C,\ P+U\)&6\\
Quadratic and rows&\(C,(P+C)/2,P,Q,C-P-Q\), products in
\eqn{quad}, \eqn{q1}--\eqn{q3}&8\\
Two patterns&\(S-2P,\, P+Q,\,2P,\,C+S,\,(P+C)/2\)&8\\
Last quotient&\(C-P-U,\ B+C+U,\ 2C-A,\ 2C,\ 2C-B,\ 2C-2B\)&8\\
\bottomrule
\end{tabular}
\end{center}
A maximum selects one listed form. Products estimated only for
denominators contribute no weights. Even allowing \(32\) per
side, subtracting and clearing fourths costs at most
\(4\cdot2\cdot32\cdot8K=2048K<10^6K\).
The long comparisons also fit since \(8(8K+8)<10^6K\).

\step{arithmetic}{A rule for adding bounds}
This section supplies the estimates in the descent. Every cost
below bounds one specified quantity. The same rational may have
a size estimate from one formula and a denominator estimate from
another. The calculation deliberately counts a repeated input each
time it occurs.

\statement{charge}{Arithmetic lemma}
Put \(T=10^4Z\), and for an integer \(r\ge1\) set
\[
                        b(r)=(2r-1)T .
\]
In this section a cost \(r\) means a bound \(b(r)\) on one of
the following quantities.
\begin{description}[leftmargin=2.7em,labelwidth=2.2em]
\item[\(\mathsf D\)] The logarithm of a rational denominator.
\item[\(\mathsf S\)] The log error at the weight asserted in the proof.
For an upper estimate only the upper error is bounded.
\item[\(\mathsf H\)] The height of a small rational or of a polynomial
with small coefficients, defined below.
\end{description}
For a polynomial \(P\) over \(\Q\), take the least common positive
denominator \(d_P\) of its coefficients, with \(d_0=1\). Use
\[
     h_*(P)=\log\max(d_P,\|d_PP\|_1).
\]
This is the earlier height on constants and bounds the heights of
all coefficients. A monomial shift costs nothing.

\run{Proof of the addition rule}
Inputs of costs \(r,s\) give the following bounds at cost \(r+s\).
\begin{enumerate}[(i)]
\item For \(\mathsf D\) use the product of denominators for both
a product and a sum. For \(\mathsf H\) multiply the common
denominators and use the triangle inequality and convolution.
A sum adds at most \(\log2\) to \(b(r)+b(s)\), which fits since
\(b(r+s)-b(r)-b(s)=T\).
\item For \(\mathsf S\), products add errors, sums at the maximum
weight add at most \(\log2\) for an upper bound. The lower bound
holds for like signs, or for a unique largest term as on \pg{sepmargin}.
A size ratio uses a two-sided estimate for its divisor.
\item Inverting a nonzero small scalar preserves \(\mathsf H\).
Thus division by it adds its cost. Converting an upper weight
zero and a denominator bound to \(\mathsf H\) adds the two costs,
since \(h(x)=\log\den(x)+\log^+|x|\).
\end{enumerate}
Here \(\log^+t=\log\max(1,t)\) for \(t\ge0\). Signs and absolute values are free for scalars.
A nonzero small scalar has two-sided weight zero at its height cost.
All arithmetic used below is given by the displayed costs and the
rules above. None of the comparisons requires a computer calculation.

\phantomsection\label{sepmargin}
\run{Separation and the end of the arithmetic lemma}
We check all rows under the provisional limit \(r\le10^4\).
The resulting error bound is
\[
              b(10^4)<2\cdot10^8 Z,\qquad
             100 b(10^4)<\Delta/10 .
\]
At a strict weight comparison the gap exceeds \(\Delta\).
A sum of up to \(10^4\) lower terms has modulus relative to one
leading term at most \(10^4\exp(2b(10^4)-\Delta)<1/2\).
Thus the lower estimate loses at most \(\log 2\). For this use,
sum the lower terms first and add the leading term last.
Two inconsistent exact weights for the same nonzero value are
impossible. A strictly negative upper weight and a controlled
denominator force zero, and every polynomial comparison in
\sect{rules} is valid since a test point of positive weight has log modulus at
least \(\Delta-b(10^4)>\log(1+e^{2b(10^4)})\).
This proves the arithmetic lemma whenever the indicated cost limit
is respected. We verify it by substitution below.\qedmark

\run{Conventions for checking an individual line}
A listed number is an upper bound, so it may be rounded up.
An input of cost one contributes one per occurrence, including in
a power. A rational depending only on the indices, signs and \(n\)
has cost one whenever it meets the test in \sect{initialcost}.
We group such factors before counting. For example
\(2\tau Mps/n\) costs \(1+1+1=3\), since \(2\tau M/n\)
is one such scalar. A change of sign needs no factor. Formal
variables carry no cost, and a monomial of coefficient one may
always be charged one.

\run{Two kinds of division}
For \(R=F/c=G\), use \(r_F+1\) for size by the first
formula and the denominator cost of \(G\) by the second. If the
upper weight of \(F\) is \(C\), add these costs to obtain height.
If it is strictly below \(C\), conclude \(F=0\). No estimate of
\(\den(1/c)\) is involved. Purely algebraic cancellations in exact
identities do not enter the calculation.

Each of the following estimates uses addition of the displayed
costs. A denominator bound by itself makes no claim about size.

\step{initialcost}{Starting values and arbitrary powers}
\run{Scalars of cost one}
Take ratios of integer polynomials in \(n,m,\ell,j\) and signs,
of total degree at most ten and coefficient sum at most \(10^6\)
in each part, with a nonzero denominator. The numerator and
denominator before cancellation have log moduli, when nonzero,
at most
\[
 \log(10^6)+10\log\max(N,K+1,2)\le24 Z<T .
\]
This includes \(I\) in \sect{double}, \(M,J,L_1,T_*\), the
index factors in the row formulas, and \(H,f,g\) in
\eqn{linear}. It does not include expressions in \(a,w,k\)
or any other entry or root.

\run{Other data of cost one}
\begin{itemize}
\item Current entries have log errors at most \(50Z\) and log
denominators at most \(2Z\). Current roots have log denominators
at most \(Z\), and log errors at most \(51Z\) for positive total
weight. At zero total weight their heights are at most \(52Z\)
by the upper bound \(\sqrt{e^{100Z}+N}\) and the denominator.
\item For \(W_p,X_p,Y_p,u_p\), \sect{reduction} gives log denominators
at most \(10Z\). The coefficients \(A_j,B_j\) in \sect{row}
cost one for \(\mathsf D\) only, since on the original input
\((K+1)\log N\le2Z\), and on the auxiliary input they vanish.
\item In \sect{boundary} the errors of \(T_+,T_-\) are at most
\(10Z,14Z\) or \(220Z,330Z\), respectively. On a boundary \(|T_-|<|T_+|/2\), so each
of \(|W_p|,\sqrt{c/p}\,|X_p|\) lies between \(|T_+|/4\) and
\(|T_+|\). This costs at most \(\log4\) beyond the first error.
From \(cu_p=W_p^2-n\) the error for \(u_p\) is at most
\(2(220Z+\log4)+\log2+50Z<1000Z\) on (ii) and
\(2(10Z+\log4)+\log2+W<50Z\) on (i).
The identity \(X_p^2=pu_p+n\) then bounds the error for \(X_p\)
at weight \((P+C)/2\) by \((50Z+1000Z+\log2)/2<T\).
Off the boundary use only \eqn{away} and \eqn{Wlower} until
the direct estimates in \sect{newlabel}.
\end{itemize}

\run{Forward powers}
On pp.~\pageref{positive} and \pageref{repeat}, the bracket product
is \(n(1-c/p)\) or \(n(1-c/q)\). The original bracket
bounds there are at most \(10W\), and multiplication by a power
gives at most \((4j+10)W\le9Z\). On the second input \(j\le1\),
so even \(1000Z\) suffices. These are direct bounds on log errors.
Neither a matrix power nor an index-dependent product is evaluated
by iterating the arithmetic lemma.

\step{triplecost}{Triple identities and translations}
\run{Triple identities, \sect{triple}}
All entry and root inputs to the following computations have the
costs in \sect{initialcost}. For \(u_p\) before a new label is assigned
we use them only on a boundary. Write \(E=e/n\).
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Expression & Type & Cost calculation\\
\midrule
\(F=n(p+c+u)+2pcu\)&\(\mathsf D,\mathsf S\)&\(4+4=8\)\\
\(e=F-2s_pYV\)&\(\mathsf D\), upper \(\mathsf S\)&\(8+4=12\)\\
\(2F-e=F+2s_pYV\)&\(\mathsf S\) in \eqn{ewt}&\(8+4=12\)\\
\((c-p-u)^2-4(pu+n)\)&\(\mathsf S\) in \eqn{ewt}&\(2\cdot3+1+3=10\)\\
\(e\) by division in \eqn{triple}&\(\mathsf S\) in \eqn{ewt}&\(2+10+12=24\)\\
\(E\) in \eqn{ewt}&\(\mathsf D,\mathsf S\)&\(13,\ 25\) respectively\\
\(E\) if its weight is zero&\(\mathsf H\)&\(13+25=38\)\\
\bottomrule
\end{tabular}
\end{center}
The size costs for \(F\) and the bracket refer to \eqn{ewt}.
For \(P=U=0\) use the upper estimates only.
For the bracket one can group all terms other than \(c^2\)
after expansion. Equivalently first estimate \(c-p-u\) by
dominance, square, and compare with \(4(pu+n)\).

\run{Two entries of the largest weight}
In the notation of \sect{triple}, \(\mathsf D(k)\) costs four from
\(s_pY-pV\). For size, the numerator \(np(c+u-p)+n^2\)
costs \(5+2=7\), and the denominator \(s_pY+pV\) costs four.
Thus \(\mathsf H(k)\) costs \(4+7+4=15\).
The height of \(k^2-n^2\) costs \(32\). If \(P>0\), dividing for
size by \(p\) costs \(33\), against \(\mathsf D(e)\) of cost \(12\).
If \(P=0\), the same division gives \(\mathsf H(e)\) at cost \(33\).
Then \(E,v,T_p\) of \eqn{quad} have height costs \(34,16,35\),
respectively. Nonnegativity of \(e\) follows from \(n^2+ce\ge0\)
using its denominator bound. No height of \(1/p\) is needed
for \(P>0\).

\run{Translations}
For \(h=(W_a-W_b)/c\), when both first coordinates have
upper weight \(C\), the upper size cost is three and the
denominator cost is two by \(Y_a-Y_b\). Thus \(\mathsf H(h)\)
costs five. Adding or subtracting up to two signs gives cost seven.
For \(c-p>0\) the denominator costs two. Thus \(c(c-p)>N\),
and \(p(c-p)>N\) when \(P>0\), even at a tie of labels.

\step{transcost}{Translations and the first quotient}
\run{Affine obstruction, \sect{translate}}
Write \(Y\) in place of \(c\).
If \(W'=P(Y)\) is affine of polynomial height cost \(w\), then
\[
 P(Y)^2-2vYP(Y)+Y^2+T_pY-n
\]
costs \(2w+(1+16+w)+1+35+1=3w+54\).
The translation difference has coefficients
\[
         2(h-v'+v),\quad h^2-2v'h,\quad T_2-T_1
\]
of costs \(1+7+16+16=40,\ 14+1+16+7=38,\ 70\).
If one solves for \(W'\), its polynomial costs at most
\(38+70+40=148\). If the first coefficient is zero the remaining
polynomial costs \(108\). In the sign tests \(s_p=h c\) implies
\(\mathsf D(h^2c-p)\) costs \(2\cdot7+1+1=16\), while \(n/c\)
has size cost two at weight \(-C\). The test with \((|X|-p)(|X|+p)\)
uses cost two for the denominator of the difference and three
for its size by division, whenever the indicated roots are inputs.

For example, if the two signs in \sect{double} were both \(\sigma\),
then \(W_a-W_b=hc\) gives
\[
  \frac{s}{c}=\frac{\sigma h}{2}+
           \frac{1-\sigma\epsilon_a+\sigma\epsilon_b}{2}.
\]
The right side costs \(1+5+1=7\). This explains why the factor
\(1/2\) in this sign test fits the same allowance.

\run{Exact row, \sect{row}}
Starting coordinates in every row are signed reduced coordinates
or signed roots of the input, including \((\sigma t,r)\) after
the shift. Thus the denominator costs are
\[
 \res_p=A_jW'+B_jX'\ \ (4),\qquad
 \res_p^*=\res_p+(2\epsilon j(j+1)/n)p\ \ (6).
\]
No size bound on a remainder enters any quotient.

\run{Two positive boundary weights}
For \eqn{q1} the right side has denominator cost
\(6+6+1+(1+2+2)=18\). If \(m=\ell\) the numerator is the
index constant \(I\) of cost one. Otherwise, after multiplication
by \(s\) and subtraction, the two expressions in \sect{double} give
\[
\begin{array}{ll}
 \mathsf D\big(sF_1/c-2\sigma(M-J)a^2/n\big)
           &\text{cost }1+18+3=22,\\
 \mathsf S\big((Is+2\sigma(M-J)a)/c\big)
           &\text{cost }2+2+1=5 .
\end{array}
\]
The two quotients occur in alternative cases. No upper estimate on
\(F_1/c\) is used when \(m\ne\ell\).

\step{shiftcost}{The shifted pair and the second quotient}

If \(B=0\), the equations in \(k^2,T_a,T_b\) use the heights
in \sect{triplecost} and exact cancellation of \(b-a\).
If \(0<B<C\) the coefficients of \(c,t,b,1\) in
\sect{doublezero} cost at most \(39,24,1,35\), using
\(2\cdot7+1+16+7+1=39\) for the first.
If \(B=C\), the shifted pair uses one translation of cost at most
seven. In the sign test for \(sY\), \(k/n\ge1\) and \(t<c\)
give \(2ac(k/n)-at\ge ac\). Only the cost \(15\) of \(k\)
and the size cost two of \(ac\) are needed.

For \eqn{q2} group \(B_*=\sigma Jb-(\sigma j^2+j)a\) and
\(C_*=\eta(2\ell+1)/2-jk/n\), with costs \(4\) and \(17\).
Here \(C_*\) has small height. Then
\[
\begin{array}{ll}
 \mathsf D(F_2/c) & (1+4+1)+(1+6+4+1)=18,\\
 \text{upper }\mathsf S(F_2/c) &(4+17+1)+1=23,\\
 \mathsf H(F_2/c)&18+23=41.
\end{array}
\]
Write \(b=h_bt-c+i_b\), with \(h_b=2k/n\) and
\(i_b=a-(n^2-k^2)/(an)\). Their costs are \(16,35\).
Put \(J'=\sigma J,\ G'=-(\sigma j^2+j)\).
Solving gives the following affine polynomial for \(t\),
\[
      \frac{(F_2/c+J')Y-(J'i_b+G'a)}{J'h_b+C_*}.
\]
The denominator is nonzero by \sect{doublezero}. Its cost is
\(1+16+17=34\), so the polynomial costs
\(41+1+36+2+34=114\). It may be used in the affine obstruction.

\run{Normalization on a single boundary}
For \(P=C\), the signed-root adjustment in \(W_p-W_q\)
adds at most two signs to a translation. For \(P<C\) the same
bound applies. In the quadratic argument when \(P=0\), the two
coefficients of \(c^2,cW_q\) cost \(39,24\) as above. First
\(|W_q|/c<e^{-\Delta/2}\) suppresses all other terms after
division by \(c^2\). Then \(1/|W_q|<e^{-\Delta/3}\) and the
same ratio suppress all other terms after division by \(cW_q\).
These divisions are only for size.

\step{singlecost}{The third quotient and the single boundary}
\run{Denominator of \eqn{q3}}
Work with the normalized signs in \sect{single}. In the denominator
calculation expand the right side of \eqn{q3} into three pieces.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Source of denominator bound & Cost\\
\midrule
\(s(\res_p^*-\res_q)\)&\(1+6+4=11\)\\
\((2\tau M/n)p^2-(2\tau\ell^2/n)qp\)&\(3+3=6\)\\
\(-\lambda\ell-(2\lambda\ell/n)pq\)&\(1+3=4\)\\
\bottomrule
\end{tabular}
\end{center}
Thus \(\mathsf D(\kappa_3)\) costs \(21\).
For size the four terms of \(F_3\) have costs
\(2,2,2,1+r_E\), where \(r_E=25\) by \eqn{ewt} for \(Q<C\).
For \(Q=C\) use \(r_E=34\) if \(P=0\), and discard \(E=0\)
if \(P>0\). Thus the upper cost for \(F_3/c\) is at most \(42\).

\run{Consequences}
If \(Q<C\), the upper weight is strictly negative. This gives
\(F_3=0\). If \(Q=C\), the upper weight is zero. Then
\(\mathsf H(\kappa_3)\) costs \(21+42=63\). This is the only quotient needed before comparing the two largest terms.

\run{When \(Q=C\)}
On \pg{linear} we can take height costs \(16,64,1\) for
\(\nu,h_1,i\), respectively. The upper size cost of \(j_0\) is
\(2+(1+34)+1=38\). Thus \(J_0=j_0-p-E\) costs \(73\) for upper size.
The two leading coefficients cost
\[
 1+32+64+2(1+64)=227,\qquad 1+1+32+1+65=100
\]
for height. In the remainder the five terms are
\[
 4\nu^2(j_0c+n),\quad -i^2s^2,\quad -2(1+h_1)J_0c,\quad
 -2iJ_0s,\quad -J_0^2 .
\]
They cost \(73,4,140,76,146\) for upper size, a total of \(439\).
Their upper weights are at most \(P+C\) since \(P<S=(P+C)/2\).
In the final comparison \(i+2\) costs two for height and \(p-j_0\)
costs \(39\) for upper size.

\step{chicost}{The small combination and the discriminant}
In \eqn{linear}, \(H,f,g\) are index constants. In the repeated case
\(H=1+2\mu\ell,\ f=0\) and
\[
 g=(2\mu m^2/\ell-1)+(2\mu\lambda m/\ell)w/a .
\]
This costs \(1+3=4\) for height since \(A=0\). Use costs \(1,1,4\)
in both applications. The difference \(v=qs-rt\) costs four for
denominator, and \(h=s+2pv/n\) costs \(1+2+4=7\).
For \eqn{chi} we have
\[
\begin{array}{c|l|l}
 &\mathsf D(\chi)&\text{upper }\mathsf S(\chi s)\\ \hline
 Q=S & 7+3=10 &(1+1+25)+(4+1+1+2)+1=36\\
 U_0=S &7+2=9&3+(1+4+2)+1=11 .
\end{array}
\]
Here \(1+1/H\) and \(1+H\) are each a single index constant.
After division for size by \(s\), the height cost for \(\chi\)
is at most \(10+36+1=47\), rounded up to \(50\).
The denominator cost for \(R\) is at most \(1+4+2=7\).
In \eqn{short} the denominator therefore costs \(1+7+50+1=59\),
whereas the size calculation costs \(2\cdot50+1+1=102\).

\run{Discriminant test}\label{keycost}
With \(P=0\), \eqn{v} gives upper size cost
\(1+1+25+2+1=30\) for \(sh\). Thus \(\mathsf H(h)\) costs
\(7+30+1=38\), rounded up to \(40\).
In the variable \(s\), the polynomial for \(p(q-E)\) costs
\[
  1+(40+2+1)+(2+1+4+1)+1=53
\]
using the displayed formula in \sect{exception}. The polynomial for
the difference of the outer sides of \eqn{disc} has height cost at most
\[
       2\cdot53+2+2(1+40)+(1+3)+(80+3)=277 .
\]
Taking the discriminant and comparing coefficients thereafter are exact.

\run{Returning to the original tuple}
For the cubic gap in \sect{gap}, the denominator of the difference
quotient costs two. The quadratic in \(p\) uses only algebra.
In the last alternative \(a+b=c+u\), the size bound on the left
costs two and the right side is at least \(c\).

In \sect{newlabel}, when \(A<C\), the error for \(W_*\) is at most
\(20Z\), giving at most \(40Z+\log2+W<50Z\) for \(u\).
At \(A=C\), use \(c\le e^{C+W}\), \(t\ge e^{C-2Z}\).
Then \(3Nc/t\le3e^{4Z}\) and \(N^2/(ut)\le e^{6Z-C}\).
Together these give \(|k|\le e^{6Z}\). When the corresponding
\(e\ne0\), its denominator divides \(N^{2K}\), so
\(u\le (e^{12Z}+e^{2Z})e^{2Z}<e^{20Z}\).
In both branches \(u\ge e^{-2Z}\) and \(\den(u)\mid N^{2K}\).
The roots there have denominators dividing \(N^K\).
The auxiliary lemma therefore starts with the exact input bounds
in \sect{initialcost}. Its only output used later is the strict
inequality \eqn{smaller}. The later calculations use only the original tuple and its first reduction.

\step{fourcost}{The last quotient and the radical eliminations}
\run{Sizes and denominators in \eqn{Q}}
For the original common \(u\), put \(E_p=e_p/n\).
The denominator cost for \(E_p\) is \(13\). Its upper size cost
is \(25\) by \eqn{ewt} when \(P+U>0\) and \(P,U<C\).
For \(P=U=0\) the defining sum for \(e_p\) gives upper weight
\(C\), at cost \(12\) before division by \(n\). If \(U=0,P=C\)
in the repeated case, the two-largest-weights calculation with
the small entry singled out gives height cost \(34\) instead.
This last case will be treated separately in \sect{repcost}.

For the distinct-entry branches and for \(A=B=U=0\), use
\[
 Q_p=(2j^2+\lambda_pj)p+\lambda_pj\,u-\lambda_pj E_p,\qquad
 D_p=W_*\res_p+(2j^2/n)pu+\lambda_pj+(2\lambda_pj/n)pu .
\]
The following estimates are independent of any cancellation.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Cost\\
\midrule
\(\mathsf D(Q_p)\) & \(2+2+1+13=18\)\\
Upper \(\mathsf S(Q_p)\)& \(2+2+1+25=30\)\\
\(\mathsf D(D_p)\)& \(1+4+3+1+3=12\)\\
\(\mathsf D(\kappa)\) from \(D_b-D_a\)& \(12+12=24\)\\
Upper \(\mathsf S(\kappa)\) from the numerator& \(30+30+1=61\)\\
\(\mathsf H(\kappa)\) at upper weight zero& \(24+61=85\)\\
\bottomrule
\end{tabular}
\end{center}
When \(A+U>0\) in the distinct case, both \(P+U\) are positive.
The numerator then
has upper weight below \(C\), so the conclusion is instead
\(\kappa=0\). Opposite signs on the two \(E_p\) contributions
inside \(Q_a,Q_b\) make their difference a sum in modulus.

\run{Secant after exact cancellation}
In \eqn{secant} the left side costs \(1+1+8+24+24=58\)
for size. On the right \(n^2(a+b-2(c+u))\) costs at most
\(2+1+1+1+2=7\), and \(2(n+2cu)e_a\) costs
\(1+1+3+24=29\). The weights used in comparing these terms
were derived in \sect{distinct}. In particular no estimate for
\(1/(b-a)\) occurs.

\phantomsection\label{radcost}
\run{One radical, \eqn{onerad}}
Use \(\mathsf H(\kappa)\) of cost \(85\).
Since \(A=U=0\), the heights of \(a,u,|X_a|\) cost one.
The three coefficients \(I,J,G\) cost
\[
           1+1+3+85=90,\qquad 2,\qquad 2 .
\]
The nonzero \(Q_b\) has size cost \(30\) at its exact weight
\(C-B\). This estimate uses \(C>3B\), which makes the \(E_b\)
term the unique largest one. After squaring as on \pg{radicals}
the relevant grouped terms have the following bounds.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Term or coefficient & Type & Cost\\
\midrule
\(I^2-G^2au\)&\(\mathsf H\)&\(180+4+2=186\)\\
\(-2I c Q_b\)&\(\mathsf S\)&\(1+90+1+30=122\)\\
\(Q_b^2\)&\(\mathsf S\)&\(60\)\\
\(2IJ-G^2n(a+u)\)&\(\mathsf H\)&\(1+90+2+4+1+2=100\)\\
\(-2JQ_b\)&\(\mathsf S\)&\(1+2+30=33\)\\
\(J^2-G^2 n^2\)&\(\mathsf H\)&\(4+4+2=10\)\\
\bottomrule
\end{tabular}
\end{center}
Multiplying the first and fourth coefficients by their respective
powers of \(c\) adds two and one. Their full sum with the other
terms has upper size cost at most \(514\). The lower bound for
a leading term is used only if its grouped coefficient is nonzero.

\run{Two radicals, \eqn{rad}}
For \(A=B=U=0\), use the same height bound for \(\kappa\).
Each \(R_p(Y)\) costs \(4\), \(G_p\) costs \(2\), and \(I_p(Y)\)
costs \(2+1+1+3=7\). The cost of \(I_1(Y)\) is
\(7+7+85=99\). The inner expression to be squared in \eqn{rad}
costs \(2\cdot99+2(4+4)=214\). The resulting polynomial costs
\[
                       2\cdot214+1+8+8=445 .
\]
This covers the case of one repeated entry of weight zero as well.
After establishing that the polynomial vanishes identically, the
simple-zero test is exact and needs no comparison at a large point.

\step{repcost}{The repeated cases}
\run{Both labels zero}
Once \eqn{rad} is an identity the deductions \(ab=-n\) and
\(u=b\) involve no size comparison. For \eqn{high} the scaled
recurrence in \sect{repsign} gives an integer polynomial of coefficient
sum at most \(3(10e^W)^m\). Its logarithm is at most
\(\log3+K(W+\log10)\le2Z\). This estimate uses \(K\ge2\)
and \(W\ge\log100\) directly. No degree-dependent use of a
small reciprocal is made.

\run{Only \(A=0\)}
For \eqn{repeat}, \(w\) has cost one and \(Q'_a\) has height
cost \(4\). The denominator cost of \(D'_a\) is
\(1+4+1+1+4=11\). For \(D_b\) use \(12\) from \sect{fourcost},
so the denominator cost of the quotient is \(23\).
If \(B<C\), the numerator costs at most \(4+30=34\) at upper
weight below \(C\). In the ensuing application of \eqn{key}
use the repeated \(g\) in \sect{chicost}.

If \(B=C\), use \(34\) for the height of \(E\).
Thus the upper size cost for \(Q_b\) is \(2+2+1+34=39\).
Writing \(\kappa'\) for the quotient, we get height cost
\(23+4+39+1=67\). With \(Y\) in place of \(c\), set
\[
 b(Y)=\frac{Q'_a-\mu\ell a+\mu\ell E-\kappa' Y}{2\ell^2+\mu\ell},
 \qquad
 t(Y)=\frac{n(b(Y)+Y-a)+(n^2-k^2)/a}{2k}.
\]
These cost \(4+2+35+67+1=109\) and
\(1+109+1+1+33+1+15=161\). The affine obstruction costs
\(3\cdot161+54=537\).

\run{Conclusion}
The three substitutions in the quadratic have respective costs
\(3\cdot148+54=498,\ 3\cdot114+54=396,\ 3\cdot161+54=537\).
The largest individual cost in these calculations is \(537\), below
the provisional \(10^4\). It corresponds to
\(b(537)=10\,730\,000Z\). This verifies all the deferred comparisons
and completes the proof of Theorem 2.\qedmark

\section[Widely separated entries]{A sharper exponent for widely separated entries}\label{bennett}
Dujella proves \(d\le c^{131}\) in \cite[Lemma 2]{size}
and \cite[Lemma 5.2.6]{book}
when \(c>b^{11}N^{11}\). We obtain a smaller exponent by retaining
the dependence on the ratio \(a/b\) in his estimate (5.12).
The estimate for \(d\) is independent of the descent.

\run{Simultaneous approximation}
We use the following form of the construction of Bennett \cite[\S3]{Ben}
with the constants in \cite[(5.12)]{book}. For clarity, Appendix~\ref{resproof}
proves the precise estimate needed here and in \sect{extension}.

\statement{approxlemma}{Approximation lemma}
Let \(d_0<d_1<d_2\) be three integers, one of them zero, and let \(T\) be a
positive integer with \(\eta=\max_j|d_j|/T\le1/2048\).
Write \(h\le h'\) for the two adjacent gaps in order of size, and put
\[
 \Pi=\prod_{i<j}(d_j-d_i),\quad
 \zeta=h^2(h+2h'),\quad
 \gamma=\frac{\Pi^2}{\zeta}
 =\frac{(h')^2(h+h')^2}{h+2h'},\quad
 L=\frac{1.68 T^2}{\Pi^2},\quad P_*=32.04 T\gamma .
\]
Suppose \(L>1\). If \(q\ge1,p_0,p_1,p_2\) are integers with \(p_j=q\)
for the index with \(d_j=0\), then
\[
 \max_j\left|\sqrt{1+d_j/T}-p_j/q\right|
   >\frac{q^{-\lambda}}{130T\gamma},
 \qquad \lambda=1+\frac{\log P_*}{\log L}.
\]
In particular \(1<\gamma<(h+h')^3\), since \(h,h'\) are positive integers.

\statement{wide}{Proposition 3}
For a positive integral \(D(n)\)-quadruple with \(n\ne0\),
\[
                c>(bN)^{11}\quad\Longrightarrow\quad d<c^{37}.
\]
Thus for nonsquare \(n\) in this range
\(c\le\bb^{50653\cdot10^{54}}<\bb^{10^{59}}\).

\begin{proof}
Put \(z=\sqrt{cd+n},\ x=\sqrt{ad+n},\ y=\sqrt{bd+n},\
s=\sqrt{ac+n},\ t=\sqrt{bc+n}\).
These are positive. As in \cite[\S5.2.1]{book}, set
\[
 u=\log b,\quad w=\log N,\quad C=\log c,\quad x_0=a/b,
\]
\[
 \gamma=b^3 N^3 G(x_0),\qquad
 G(\xi)=
 \begin{cases}
 (1-\xi)^2/(2-\xi),&0<\xi\le1/2,\\
 \xi^2/(1+\xi),&1/2\le\xi<1 .
 \end{cases}
\]
We have \(G<1/2\) by direct comparison and
\begin{equation}\label{eq:Gbound}
                  \xi(1-\xi)^2 G(\xi)<1/20 .
\end{equation}
For \(\xi\le1/3\), use \(\xi(1-\xi)^4\le4^4/5^5\) and
\(2-\xi\ge5/3\). On \([1/3,1/2]\) the numerator decreases
from \(16/243\), and \(2-\xi\ge3/2\).
For \(\xi\ge1/2\) use \(\xi^2(1-\xi)^2\le1/16\) and
\(\xi/(1+\xi)\le1/2\).

Put \((\alpha,\beta)=(1.68,32.04)\), so that
\(\alpha/\beta>1/20\) and \(\log\alpha<0.54\). Define
\[
 V=\frac{\alpha c^2}{(b-a)^2N^6},\qquad
 U=\frac{V}{\beta abc\gamma}.
\]
By \eqn{Gbound}, \(U>c/(b^7N^9)>1\), and \(V>1\).
In the approximation lemma take \(T=abc,\ q=abz\).
The three offsets \(0,na,nb\) correspond to the numerators
\(abz,tay,sbx\), respectively. For \(n<0\) reverse both lists.
Since \(\eta=N/(ac)<1/2048\) by \(c>(bN)^{11}\) and \(b\ge2\),
and \(\Pi=N^3 ab(b-a)\), the lemma applies with \(L=V\).
The two adjacent gaps are \(Na,N(b-a)\) in some order, giving
precisely the above \(\gamma\). Thus the exponent in the lemma is
\(1+\log(\beta abc\gamma)/\log V\).

For \(i=a,b\), put \(s_i=\sqrt{ic+n},\ x_i=\sqrt{id+n}\).
Rationalizing as in \cite[Lemma 5.2.5]{book} gives
\[
 \left|\frac{s_i}{\sqrt{ic}}-\frac{s_ix_i}{iz}\right|
  =\frac{s_iN(c-i)}{iz\sqrt c\,(z\sqrt i+x_i\sqrt c)}
  <\frac{cN}{az^2}.
\]
Indeed \(s_i<\sqrt{ic}\) for \(n<0\), while \(s_i<2\sqrt{ic}\) and
\(x_i\sqrt c>z\sqrt i\) for \(n>0\). The approximation to \(1\) is exact.

With \(\lambda_1=\log U/\log V>0\), this gives
\[
 (130abc\gamma)^{-1}(abz)^{\lambda_1-2}
       <\frac{cN}{az^2},\qquad
 \log z<\frac{\log(130a^2b^3c^2N\gamma)\log V}{\log U}.
\]
The factor \((ab)^{\lambda_1}\ge1\) has been dropped.
Use \(G<1/2,\ \log65<4.2,\ \log\alpha<0.54\) and the bound on \(U\).
Then
\[
 \log z<
 \frac{(2C+8u+4w+4.2)(2C-6w+0.54)}{C-7u-9w}<19C.
\]
To check the last inequality put \(v=C-11(u+w)>0\).
The difference between \(19C(C-7u-9w)\) and the numerator is
\[
 176u^2-108.6u-2.268+(202u-81.24)w+2w^2
       +(181u+163w-9.48)v+15v^2,
\]
positive since \(u\ge\log2>2/3,\ w\ge0\).
Thus \(z<c^{19}\), so integrality gives \(z\le c^{19}-1\).
Since \(N<c\), we have \(cd=z^2-n\le(c^{19}-1)^2+N<c^{38}\)
for either sign of \(n\). Hence \(d<c^{37}\).
The second claim follows from \eqn{descent} with \(37^3=50653\).
\end{proof}

The condition \(c>(bN)^{11}\) can fail for triples with arbitrarily large \(\log c/\log\bb\). For example, for fixed \(n\), the triples of \cite[\S5.1]{book}
\(\{1,r^2-n,(r+1)^2-n\}\) with large \(r\) have \(b/c\to1\). Appendix~\ref{power} covers the entire
range, including the part where this approximation gives no estimate.

\section[Height and counting]{Fourth entries and the number of quadruples}\label{ext}

For a positive shift, \cite[Lemma 9.1]{S} bounds both the number of
extensions of three fixed positive integers and the logarithm of each
extension by a polynomial in \(c+N\). We give explicit estimates for either
sign. Throughout this section \(n\ne0\). Only \sect{global} requires that
\(n\) be nonsquare.

\step{fixed}{\texorpdfstring{An explicit height bound for fixed \(a,b,c\)}{An explicit height bound for a fixed triple}}
We prove \(\log d<(\bb c)^{30}\) for either sign of \(n\ne0\).
Put \(W=(\bb c)^6,\ H=\log d\), independently of the descent notation.
The cases \(d<2N\) and \eqn{sqprod} are immediate. Otherwise all of
\(ab,ac,bc\) are nonsquares.

\run{Units}
For \(1<D\le c^2\) nonsquare we need a norm-one unit
\(\varepsilon\in\Z[\sqrt D]\) with \(1<\log\varepsilon<W\).
For \(1\le j\le(4c)^4\), put \(Q_j=(4c)^j\). Two of the \(Q_j+1\)
fractional parts of \(i\sqrt D\), \(0\le i\le Q_j\), fall in the same
one of \(Q_j\) equal intervals. Subtraction gives \(P_j,q_j\in\Z\),
\(1\le q_j\le Q_j\), \(|P_j-q_j\sqrt D|\le Q_j^{-1}\).
For \(U_j=P_j+q_j\sqrt D\), \(m_j=P_j^2-Dq_j^2\), we have
\[
  1\le|m_j|\le2c+1,\qquad Q_j\le U_j\le(2c+1)Q_j .
\]
The lower bound follows from the norm, and \(U_j\) increases strictly.
There are at most \(2(2c+1)^3<(4c)^4\) possible signed norms with
the two residues of \(P_j,q_j\) modulo \(|m_j|\).
For \(i<j\) with equal data, \(\varepsilon=U_j\bar U_i/m_i\)
has integral coefficients and norm one. Its trace is an even integer
greater than two. Thus \(\varepsilon\ge2+\sqrt3\), and
\(\log\varepsilon\le\log(2c+1)+(4c)^4\log(4c)<W\).

\run{A small nonzero expression}
Put \(w_1=b,w_2=c\) and take such units \(\varepsilon_i\) for \(D=aw_i\).
In the real field \(F=\Q(\sqrt{ab},\sqrt{ac})\) of degree four write
\[
 \eta_i=\sqrt{ad+n}+\sqrt{a/w_i}\sqrt{w_i d+n}
       =\varepsilon_i^{k_i}\alpha_i,\qquad 1\le\alpha_i<\varepsilon_i .
\]
Here \(0\le k_i\le H+2W\) since \(1<\eta_i\le3\sqrt{ad}\).
The number \(w_i\alpha_i\) is integral and
\(\alpha_i\bar\alpha_i=n(1-a/w_i)\) in its quadratic field.
The absolute norm lies in \([1/c,N]\). Each conjugate of \(\alpha_i\)
therefore has modulus at most \(e^W\), and its reciprocal at most \(ce^W\).
For \(\gamma=\alpha_1/\alpha_2\), the multiplier
\(D_0=w_1 N(w_2-a)\le Nc^2\) clears the denominator, since
\(\gamma=\alpha_1\bar\alpha_2 w_2/(n(w_2-a))\).
The second summands of the two \(\eta_i\)'s have squares differing
by \(an(1/b-1/c)\). Rationalizing, and using the lower bound
\(\sqrt{ad/2}\) for each summand, gives
\begin{equation}\label{eq:ratio}
 0<|\varepsilon_1^{k_1}\varepsilon_2^{-k_2}\gamma-1|
 =|\eta_1/\eta_2-1|\le 2N/d .
\end{equation}

\run{Matveev's estimate}
We use the real form in \cite[Theorem 3.1]{M}. For positive algebraic
\(\gamma_i\) in a real field of degree \(D\), nonzero integers
\(b_i\) and nonzero \(\Lambda=\prod_{i=1}^{t}\gamma_i^{b_i}-1\),
\[
 \log|\Lambda|>
 -1.4\cdot30^{t+3}t^{4.5}D^2(1+\log D)
                    (1+\log B')\prod_i A_i,
\]
where \(B'\ge\max |b_i|\) and \(A_i\ge\max(Dh_{\rm W}(\gamma_i),
|\log\gamma_i|,0.16)\), using absolute logarithmic Weil height.
The two units have height at most \(W\). All conjugates of \(\gamma\)
have absolute log modulus at most \(3W\), and
\(h_{\rm W}(\gamma)\le\log D_0+3W\le4W\).
Indeed if \(D_0\gamma\) is integral, substituting \(D_0X\) in its
monic minimal polynomial bounds the leading coefficient of the
primitive polynomial of \(\gamma\) by \(D_0^{\deg\gamma}\).
Omit unit bases equal to one and terms with zero exponent. At least
one term remains by \eqn{ratio}. Use \(t\le3,D=4,\ A_i=16W,\ B'=H+5W\).
The numerical factor before \(1+\log B'\) is less than \(6\cdot10^{12}\)
by \(\sqrt3<7/4,\ \log4<1.4\), whence
\[
 H<\log(4N)+2.46\cdot10^{16} W^3(1+\log(H+5W)).
\]
The ratio of the right side to \(H\) decreases for \(H>0\). At \(H=W^5\)
the right side is at most \(W+7\cdot2.46\cdot10^{16}W^{7/2}<W^5\),
since \(\log W\le\sqrt W\) and
\(W^{3/2}\ge300^9>14\cdot2.46\cdot10^{16}\). Thus \(H<W^5\).

\step{count}{A divisor bound from a single pair}
Let \(\tau(m)\) count the positive divisors of \(m\ge1\). Fix
positive integers \(i<j\le X\) and a nonzero integer \(n\).
For an integer \(v>j\) with \(iv+n=x_i^2,\ jv+n=x_j^2\), use nonnegative
integral roots. Put
\[
 M=N(j-i),\quad
 \xi=(\sqrt j\,x_i+\sqrt i\,x_j)^2,\quad
 \xi^-=(\sqrt j\,x_i-\sqrt i\,x_j)^2,\quad
 \beta=jx_i+\sqrt{ij}\,x_j .
\]
Then \(\xi\) increases strictly with \(v\), even from a zero root. We have
\[
 \xi\xi^-=(j x_i^2-i x_j^2)^2=M^2,\qquad
 j\xi=\beta^2,\qquad 1\le\xi\le4X(XY+N)\quad(v\le Y).
\]
The second identity restricts the parity of the exponents in the first.

\run{Number of ideals}
If \(ij\) is a square, both \(\xi\) and \(\xi^-\) are positive integers.
For \(p^e\Vert M\), the exponent of \(p\) in \(\xi\) lies between \(0\) and \(2e\)
and is congruent to that of \(j\) modulo two. Hence there are at most
\(\tau(M)\) possibilities for \(v\), without imposing \(v\le Y\).

Otherwise \(\xi\) is a totally positive algebraic integer in
\(F=\Q(\sqrt{ij})\), with conjugate \(\xi^-\). Work in the full ring of
integers of \(F\). At a split prime \(p^e\Vert M\), the two exponents
of the ideal \((\xi)\) sum to \(2e\). At either prime above \(p\) the
exponent has the parity of the valuation of \(j\) there, by \(j\xi=\beta^2\).
Thus there are at most \(e+1\) allocations. At an inert prime the exponent
is \(e\), and at a ramified prime it is \(2e\). This includes \(p=2\).
Unique factorization of ideals gives at most \(\tau(M)\) ideals.

\run{Spacing within an ideal}
Let \(v'>v\) yield the same ideal, and use primes for the quantities at \(v'\).
Then \(\epsilon=\beta'/\beta>1\) is a unit, since \(\epsilon^2=\xi'/\xi\)
is a unit and hence all finite valuations of \(\epsilon\) vanish.
Its norm is one because \(\Norm_{F/\Q}(\beta)=jn(j-i)\) is fixed.
Thus \(\epsilon+\epsilon^{-1}\) is an integer greater than two and
\[
 \epsilon\ge(3+\sqrt5)/2>13/5,\qquad
 \log_2(\xi'/\xi)>11/4,
\]
where the last inequality uses \(13^8>2^{11}5^8\).
Consequently, for any upper bound \(\Xi\ge1\) on \(\xi\), the number of
admissible \(v\) in this range is at most
\begin{equation}\label{eq:paircount}
                 \tau(M)\left(1+\tfrac4{11}\log_2\Xi\right).
\end{equation}
This holds in the square case as well. In particular we may take
\(\Xi=4X(XY+N)\) when counting \(v\le Y\).

\step{extension}{A logarithmic bound for the extensions of three integers}
Let \(\mathcal T=\{a,b,c\}\) with \(0<a<b<c\) integers. Write \(E_n(\mathcal T)\)
for the number of integers \(d>c\) such that \(id+n\) is a square for every
\(i\in\mathcal T\). There is no condition on the three pairs in \(\mathcal T\).

\statement{extthm}{Theorem 3}
For every nonzero integer \(n\),
\[
 \boxed{\quad E_n(\mathcal T)<2\log_2(100Nc)
       \min_{\substack{i,j\in\mathcal T\\i<j}}\tau\big(N(j-i)\big).\quad}
\]
\begin{proof}
Put \(H=100Nc,\ Q=(6c)^{1/3}N>2N\) and
\[
 z=\sqrt{ad+n},\qquad y=\sqrt{bd+n},\qquad w=\sqrt{cd+n}.
\]
Order the solutions by \(z\), which determines \(d\) uniquely. We combine
a lower bound on the growth of three successive roots with an upper bound
for any two sufficiently large ones. This use of determinants and simultaneous
approximation follows the approach of \cite[\S\S2--3]{Ben}. All estimates
below apply to the roots themselves, with no division into Pell classes.

\run{Three roots}
Let \(u=n(a-b)/b,\ v=n(a-c)/c\). Thus
\(0<|u|<|v|<N\) and \(r=v/u>1\). For \(z>Q\) set
\[
 f=\sqrt{a/b}\,y/z=\sqrt{1+u/z^2},\qquad
 g=\sqrt{a/c}\,w/z=\sqrt{1+v/z^2}.
\]
Both are between \(1/2\) and \(2\). Take any three roots \(Q<z_1<z_2<z_3\)
and form the integer determinant \(D\) with rows \((z_i,y_i,w_i)\).
Dividing each row by \(z_i\) and scaling the last two columns gives
rows \((1,f_i,g_i)\). The \(f_i\) are distinct and the points lie on
the curve \(g=(1-r+rf^2)^{1/2}\). Its second derivative
\(r(1-r)/g^3\) is strictly negative throughout their interval.
Hence the points are noncollinear and \(D\ne0\).

Put \(t_i=z_i^{-2},\ R_i=(1+f_i)^{-1},\ S_i=(1+g_i)^{-1}\).
Subtracting the first column from each of the other two gives
\[
 1\le |D|=\frac{\sqrt{bc}}a z_1z_2z_3 |uv|
       \left|\det(1,t_i R_i,t_i S_i)_{i=1}^3\right|.
\]
For \(i<j\), rationalization yields
\[
 |R_i-R_j|=\frac{|u|(t_i-t_j)}
 {(1+f_i)(1+f_j)(f_i+f_j)}\le Nt_i ,
\]
and similarly \(|S_i-S_j|\le Nt_i\). Each minor in the first-column
expansion has absolute value \(t_i t_j|R_i S_j-R_j S_i|\le2Nt_i^2t_j
\le2Nt_1^2t_2\). Therefore
\[
 1\le |D|\le\frac{6cN^3 z_3}{z_1^3z_2},\qquad
 \frac{z_3}{Q}\ge\left(\frac{z_1}{Q}\right)^3\frac{z_2}{Q}.
 \tag{G}\label{eq:rootgap}
\]

\run{Two large roots}
Suppose \(H^{30}<z_1<z_2\). In the approximation lemma of \sect{bennett} put
\(T=bc z_1^2,\ q=bc z_1z_2\). Use the following three columns, sorted by
the top row, permuting all rows together.
\[
 \begin{array}{c|ccc}
 \text{offset}&0&bcu=cn(a-b)&bcv=bn(a-c)\\
 \text{square root}&1&f_1&g_1\\
 \text{numerator}&q&ac\,y_1y_2&ab\,w_1w_2
 \end{array}
\]
The fractions for \(bcu\) and \(bcv\) are \(f_1f_2,\ g_1g_2\).
Each error is at most \(2N/z_2^2\), since, for example,
\(f_1|1-f_2|=f_1|u|/(z_2^2(1+f_2))\).
The three offsets are distinct integers. Their span is \(bN(c-a)<H^2\)
and \(\eta=|v|/z_1^2<1/2048\). The lemma's parameters satisfy
\[
 \gamma<H^6,\quad \Pi^2<H^{12},\quad
 P_*<H^9z_1^2,\quad L>z_1^4/H^{12}>1 .
\]
With \(t=\log z_1/\log H>30\) it follows that
\(\lambda<1+(2t+9)/(4t-12)<5/3\).
Comparing the errors with the lemma gives
\[
 \frac{1}{130T\gamma q^{5/3}}<\frac{2N}{z_2^2},\qquad
 z_2^{1/3}<260N(bc)^{8/3}\gamma z_1^{11/3}<H^{13}z_1^{11/3}.
\]
Here \(260N<H\) and \(bc<H^2\). Hence \(z_2<H^{39}z_1^{11}<z_1^{13}\).

For three roots above \(H^{30}\), \eqn{rootgap} gives
\(z_3>z_1^{15/4}\) since \(Q^3<H^3<z_1^{1/4}\). Five such roots
would give \(z_5>z_1^{225/16}>z_1^{13}\), contradicting the two-root
bound applied to \(z_1,z_5\). Thus there are at most four.

\run{Lowering the threshold}
List just the roots above \(QH^{1/7}\) in increasing order and put
\(s_i=7\log(z_i/Q)/\log H\). By \eqn{rootgap},
\(s_{i+2}\ge3s_i+s_{i+1}\). Since \(s_1,s_2>1\) whenever both exist,
the first eight \(s_i\), if present, strictly exceed respectively
\[
                      1,\ 1,\ 4,\ 7,\ 19,\ 40,\ 97,\ 217 .
\]
In particular \(z_8/Q>H^{31}\). From the eighth root onward there
are at most four, giving at most eleven above \(QH^{1/7}\).

\run{Summing the two ranges}
For \(z\le QH^{1/7}\), \(d\le Q^2 H^{2/7}+N\).
Fix any pair \(i<j\) in \(\mathcal T\) and use \sect{count} with \(v=d\).
Since \(Q>2N\),
\[
 \xi\le4c\big(c(Q^2H^{2/7}+N)+N\big)
       \le8c^2Q^2 H^{2/7}<2^{-13}H^3 .
\]
Indeed \(8\cdot6^{2/3}<27\), \(c^{8/3}N^2\le(H/100)^{8/3}\) and
\(100^{8/3}H^{1/21}>200000\cdot(5/4)>27\cdot2^{13}\), since \(H\ge300\).
Writing \(\ell=\log_2 H>8\), \eqn{paircount} and the eleven exceptions yield
\[
 \frac{E_n(\mathcal T)}{\tau(N(j-i))}
 \le 12+\frac4{11}(3\ell-13)=\frac{80+12\ell}{11}<2\ell .
\]
The minimum over pairs proves the assertion.
\end{proof}

\step{global}{Counting all quadruples and completing Theorem 1}
Assume again that \(n\) is nonsquare, and put
\(X=X_*=\bb^{A_*},\ H_0=\bb^{10^{102}},\ Y=e^{H_0}\).
By \sect{strategy}, subject to Appendix~\ref{power}, we have
\(c\le X\) and \(d<Y\). The first count below uses just these bounds
and \sect{count}. In particular it does not depend on Theorem~3.

For \(m\ge1\) we use
\[
           \tau(m)\le C_\tau m^{1/1000},\qquad C_\tau=2^{11\cdot2^{1000}}.
\]
Indeed for a prime power \(p^j\), if \(p\ge2^{1000}\) then
\(j+1\le2^j\le p^{j/1000}\). Otherwise
\(j+1\le 2^{11}2^{j/1000}\), by \(e^x\ge1+x\) and \(\log2>1/2\).
There are fewer than \(2^{1000}\) smaller primes.

There are at most \(3X\) possible roots \(r=\sqrt{ab+n}\) including zero.
For each \(r\), retain \(1\le ab=r^2-n\le X^2\), giving at most
\(C_\tau X^{0.002}\) ordered factor pairs. Fix one such pair and
write \(M=N(b-a)\le NX\). Apply \eqn{paircount} to \(c\) and \(d\)
separately, ignoring their mutual square test.
Since \(\log_2 X=A_*\log_2\bb\le\bb^{178}<H_0\),
\(1+\log_2(4X(XY+N))<10H_0\). There are thus at most
\(10H_0 C_\tau (NX)^{0.001}\) choices for each entry. Multiplying gives
\[
 D_{4,n}(\infty)\le300 C_\tau^3 H_0^2 N^{0.002} X^{1.004}<X^{1.005}.
\]
For the last inequality take logarithms to base \(\bb\) and use
\(5+33\cdot2^{1000}+2\cdot10^{102}<10^{351}=0.001 A_*\).
For enumeration test \(1\le a<b<c\le X_*\) and \(c<d\le3^{H_0}\)
by the six square conditions. This proves Theorem 1 given Appendix~\ref{power}.\qedmark

\run{A count without the height estimate}
With only \(c\le X\), use \(Y=X\) in the pair bound to count \(c\).
Since \(X\ge16\), this gives at most \(4\tau(M)\log_2 X\) choices.
For each triple, Theorem~3 gives the same upper bound for the number
of choices for \(d\), since \(100Nc\le X^2\).
Consequently
\[
 D_{4,n}(\infty)\le48 C_\tau^3 N^{0.002} X^{1.004}(\log_2 X)^2<X^{1.005},
\]
using \(\log_2 X\le\bb^{178}\). This argument uses Appendix~\ref{resproof}
in place of \sect{fixed}.

\run{Signed entries}
If nonzero signed entries are allowed, simultaneous negation deals with
four negative entries. With both signs present every entry has absolute
value at most \(N\) by pairing it with one of the opposite sign, as in
\cite[\S5.2]{book}. The signed count is at most
\(2X_*^{1.005}+\binom{2N}{4}\).

\step{unitcount}{A bound in terms of distinct prime factors}
Write \(\omega(m)\) for the number of distinct primes dividing \(m\).
The following estimate makes no use of a bound on \(d\).

\statement{unitprop}{Proposition 4}
For fixed positive integers \(a<b<c\) and nonzero integer \(n\), the number of positive
integers \(d>c\) with \(id+n\) a square for \(i=a,b,c\) is at most
\[
         2^{40+8\{\omega(N(b-a))+\omega(N(c-a))+\omega(N(c-b))\}} .
\]
\begin{proof}
Put \(x_i=\sqrt{id+n}\) and \(U=\sqrt{bc}\,x_a,\ V=\sqrt{ac}\,x_b,\
W=\sqrt{ab}\,x_c\). Their pairwise differences of squares are
\(nc(b-a),nb(c-a),na(c-b)\) in the order \(UV,UW,VW\).
Thus \(t=(U-V)/(U-W)\) and \(1-t=(V-W)/(U-W)\) are nonzero.
They determine \(d\), since for \(h=U-W\)
\[
 nc(b-a)=t\,nb(c-a)+t(1-t)h^2,\qquad
             U^2=\frac{(nb(c-a)+h^2)^2}{4h^2}.
\]
For \(i<j\) in the triple write \(M_{ij}=N(j-i)\) and
\[
             \alpha_{ij}=(\sqrt j\,x_i-\sqrt i\,x_j)^2/M_{ij}.
\]
When \(ij\) is nonsquare, this is a norm-one element of
\(\Q(\sqrt{ij})\) with valuations supported over primes dividing
\(M_{ij}\), by the same norm calculation as in \sect{count}.
The group of norm-one elements with this support has rank at most \(1+\omega(M_{ij})\).
Indeed the two valuations over each split prime are opposite, and
inert and ramified valuations vanish. The kernel consists of norm-one
units and has rank at most one by the trace spacing above, applied to
positive units after discarding a possible sign. The image is a subgroup
of a finite-rank integral lattice. In particular this group is finitely
generated. If \(ij\) is square, \(\alpha_{ij}\) is a rational unit
outside those primes, with rank at most \(\omega(M_{ij})\).

Now
\[
 (t^2,(1-t)^2)=
 \left(\frac{cM_{ab}}{bM_{ac}},\frac{aM_{bc}}{bM_{ac}}\right)
 \left(\frac{\alpha_{ab}}{\alpha_{ac}},\frac{\alpha_{bc}}{\alpha_{ac}}\right).
\]
One fixed generator and the image of the three groups under the indicated
homomorphism give a subgroup of \((\mathbb C^\times)^2\) of rank at most
\(4+\sum_{i<j}\omega(M_{ij})\). Thus \((t,1-t)\) lies in its
\(\Q\)-closure, the set of pairs with some positive integral power in
the group. Beukers and Schlickewei \cite[Theorem 1.1]{BS} give at most
\(2^{8(r+1)}\) such solutions at rank \(r\). Injectivity finishes the proof.
\end{proof}

A direct use of all units in the compositum at primes over
\(P=Nabc(b-a)(c-a)(c-b)\) would give \(2^{64\omega(P)+56}\)
by the \(S\)-unit theorem on ranks. Indeed the field has degree at most four, the
three differences are units outside these primes by the identities for
their products with the sums, and the rank for pairs is at most
\(2(3+4\omega(P))\). In the refined rank estimate the variable
generators require only primes from the three \(M_{ij}\). 

\clearpage\appendix

\section[Five near-squares]{An explicit version of the five near-squares theorem}\label{power}
\statement{upper}{Proposition 5}
Let \(N\ge1\) and \(0<a<b<c<d\) be integers, and put \(\bb=100N\). Suppose that \(ab,ac,bc\) are
nonsquares and that each of \(ac,bc,ad,bd,cd\) differs from an integer square
by at most \(N\). Then
\[
             c\ge \bb^{10^{100}}\quad\Longrightarrow\quad d<c^{10^{100}} .
\]
The five errors may differ and have either sign.

We prove Proposition 5 by making the method of
\cite[Lemmas 7.1--7.4 and Theorem 7.5]{S} explicit. The first
interpolation produces a low-degree relation in two variables. Its
largest terms lead to a one-variable polynomial with small value.
The second interpolation turns this into a high-order zero. Both
constructions below use only the given four integers.

Assume to the contrary that
\[
 C=\log c\ge10^{100}\log(100N),\qquad H=\log d\ge10^{100}C .
\]
Set \(T=\log(2\sqrt d)\), \(h=\lfloor T/C\rfloor\). Then
\begin{equation}\label{eq:tiny}
 h\ge10^{99},\qquad 1/C\le10^{-100},\qquad (\log N)/C\le10^{-100}.
\end{equation}
Write \(s_i^2=ic+r_i\) for \(i=a,b\), and \(X_i^2=id+n_i\) for
\(i=a,b,c\), using positive integer roots. This is possible since
\(c>N\). We have \(1\le q_i=|r_i|\le N\) by nonsquareness, and
\(|n_i|\le N\), including zero. Define
\[
 \varepsilon_i=\sgn r_i,\qquad
 y_i=(s_i+\sqrt{ic})^2/q_i,\qquad
 W_i=X_c+\frac{\sqrt{ic}}{i} X_i \qquad(i=a,b).
\]
In \(F=\Q(\sqrt{ac},\sqrt{bc})\) the two signs are independent.
Indeed two nonsquare radicals would generate the same quadratic field
only if their ratio were rational, which would make \(ab\) square.
Thus \([F:\Q]=4\). Conjugation of the corresponding radical inverts
\(y_i\), and \(q_i y_i^{\pm1}\) are algebraic integers. Write
\[
    y=y_a,\quad z=y_b,\qquad L=\log y/C,\quad M=\log z/C .
\]
Since \(ic/N\le y_i\le6ic\), we have \(0.9\le L,M\le2.1\).

\run{Sizes at the four embeddings}
The norm \(W_i\overline W_i=n_c-cn_i/i\) is nonzero, since otherwise
\(X_c^2/X_i^2=c/i\). Its modulus lies between \(1/c\) and \(2Nc\).
Also \(1/2<W_i/(2\sqrt{cd})<2\). Hence for either choice of sign
\(\delta_i\) at an embedding \(\sigma\),
\begin{equation}\label{eq:signs}
 \log|\sigma y_i|=\delta_i\log y_i,\qquad
 \big|\log|\sigma W_i|-\delta_i T\big|\le4C .
\end{equation}
At the positive embedding \(S=W_a/W_b\ne1\), since equality would give
\((X_a/X_b)^2=a/b\). The derivative of
\(\log(\sqrt{d+n_c/c}+\sqrt{d+v})\) for \(|v|\le N\) is at most
\(1/(4(d-N))\). Comparing \(v=n_a/a,n_b/b\) gives
\begin{equation}\label{eq:close}
                    0<|\log S|<4N/d .
\end{equation}

\step{interp1}{The unknowns in the first interpolation}
Set \(J=4000,\ D=5000h\). For \(0\le i,j\le J\), let
\(\mathcal I_{ij}\) be the integer points \((k,l)\) in
\[
      |k+ih/L|\le h/20,\qquad |l+jh/M|\le h/20 .
\]
The rectangles are disjoint since \(1/2.1>1/10\). They lie in
\([-D,D]^2\) since \(J/0.9+1/20<5000\). Each interval contains
between \(h/11\) and \(h\) integers. Introduce integer unknowns
\(x_{ijkl}\), one per point, and put
\[
 P_{ij}=\sum_{(k,l)\in\mathcal I_{ij}}x_{ijkl}Y^k Z^l,
 \qquad \Phi=(ab)^J\sum_{i,j=0}^J W_a^iW_b^jP_{ij}.
\]
The number \(U\) of columns is between \(130000h^2\) and
\(2\cdot10^7h^2\), since \(4001^2/121>130000\).
At any embedding the log modulus of each weighted monomial at
\((y,z)\), before the unknown coefficient, is at most
\begin{equation}\label{eq:rect}
                       0.21hC+12JC<0.22hC .
\end{equation}
Indeed \(|iT+kLC|\le iC+2.1hC/20\), and similarly for \(j,l\).
The signs for each pair in \eqn{signs} agree. The additional costs
are \(4(i+j)C\) and \(2JC\).

\run{Integer coefficients of the weights}
Choose \(\alpha\) of the \(i\) factors to supply the radical at
\(a\), and \(\beta\) of the \(j\) factors at \(b\). Put
\((u_a,u_b,u_c)=(\alpha,\beta,i+j-\alpha-\beta)\),
\(v_p=\lfloor u_p/2\rfloor,\ e_p=u_p-2v_p\). The corresponding
term of \((ab)^J W_a^i W_b^j\) is the product of
\[
 \binom i\alpha\binom j\beta\,a^{J-\alpha}b^{J-\beta}
 (ac)^{v_a}(bc)^{v_b}
 \prod_{p=a,b,c}(p d+n_p)^{v_p}
\]
and \(X_a^{e_a}X_b^{e_b}X_c^{e_c}(\sqrt{ac})^{e_a}
(\sqrt{bc})^{e_b}\).
This equality follows by extracting the even powers of the three
roots and the two radicals. The exponents \(J-\alpha,J-\beta\)
are nonnegative. They account for every denominator of the weights.
The polynomial displayed above has degree at most \(J\) in \(d\)
because \(2\sum v_p\le i+j\le2J\).

\phantomsection\label{matrix}
\run{The integer matrix, row by row}
For \(\nu=(r,e_a,e_b,e_c)\), \(0\le r\le J\), \(e_p=0,1\), put
\[
 B_\nu=d^r X_a^{e_a}X_b^{e_b}X_c^{e_c}
                  (\sqrt{ac})^{e_a}(\sqrt{bc})^{e_b}.
\]
Define \(b_{ij,\nu}\) by summing the coefficient of \(d^r\)
in the preceding expansion over choices of \(\alpha,\beta\)
with the prescribed parities. Coefficient extraction is formal,
with \(n_a,n_b,n_c\) fixed. Then
\[
  (ab)^J W_a^iW_b^j=\sum_\nu b_{ij,\nu} B_\nu,\qquad
  \Phi=\sum_\nu B_\nu\Phi_\nu,\quad
  \Phi_\nu=\sum_{i,j} b_{ij,\nu}P_{ij}.
\]
The two radical parities are already determined by the root
parities, so there are at most \(8(J+1)\) components. No linear
independence is needed. The powers of \(a,b\) cost at most
\(c^{2J}\), and the even radical powers at most \(c^{2J}\).
Since the coefficient sum of each \(pd+n_p\) is at most \(2c\),
summing the two binomial expansions gives
\[
        \sum_\nu |b_{ij,\nu}|\le c^{4J}(2c)^J4^J\le c^{10J}.
\]

\run{Rows}
For every \(\nu\) and \(u,v\ge0\), \(u+v<h\), set the Taylor
coefficient of bidegree \((u,v)\) in \(Y^D Z^D\Phi_\nu\) at
\((\varepsilon_a,\varepsilon_b)\) equal to zero. The entry
in column \((i,j,k,l)\) is
\[
 b_{ij,\nu}\binom{D+k}u\binom{D+l}v
      \varepsilon_a^{D+k-u}\varepsilon_b^{D+l-v}.
\]
For example, a column with \(i=2,\ j=0\) contributes through
\[
 (ab)^J W_a^2=(ab)^J\left(cd+n_c+
        \frac{c}{a}(ad+n_a)+\frac{2}{a}X_aX_c\sqrt{ac}\right).
\]
Only the rows with root parities \(000\) or \(101\) can be nonzero
for that column. In all columns an oversized lower binomial index
makes the entry zero.
Thus all entries are integers of modulus at most
\(c^{10J}2^{4D}\le e^{10^6(C+h)}\). There are at most
\(4(J+1)h(h+1)<16100h^2\) rows.

\run{Box argument}
Put \(P_0=10^7(C+h)\). Inputs from \(0\) to \(\lfloor e^{P_0}\rfloor\)
give more than \(e^{UP_0}\) vectors. Each row takes at most
\(3U\exp(P_0+10^6(C+h))<e^{2P_0}\) integer values, since
\(\log(3U)<32h\). The number of columns exceeds twice the
row count. Subtract two inputs with equal outputs. The resulting
kernel vector is nonzero and has maximum modulus at most \(e^{P_0}\).
Disjoint supports and nonzero weights give \(\Phi\ne0\).

\step{transport}{Clearing after the change of centre}
Let \(A_{uv}\) be the coefficient of \(X^u Z_1^v\) in
\(\Phi(y(1+X),z(1+Z_1))\), interpreted as a formal power series.
For \(m=u+v\le h/4\) we claim
\begin{equation}\label{eq:transport}
       \frac{(q_a q_b)^{3D}A_{uv}}{c^{\lfloor(h-m)/2\rfloor}}\in\OO_F .
\end{equation}
The multiplier \((ab)^J\) is already in \(\Phi\).
We now account for the two Laurent variables separately.
Work in \(F'=F(\sqrt c)\). For \(i=a,b\),
\[
 q_i(y_i-\varepsilon_i)=2\sqrt{ic}(s_i+\sqrt{ic})
                         \in\sqrt c\,\OO_{F'} ,
\]
since \(\sqrt i=\sqrt{ic}/\sqrt c\) is an algebraic integer.

Because each component vanishes through total degree \(h-1\),
the expansion of \(Y^DZ^D\Phi\) is a sum of
\[
             b_{\alpha\gamma}(Y-\varepsilon_a)^\alpha
                          (Z-\varepsilon_b)^\gamma ,
\quad  b_{\alpha\gamma}\in\OO_F,\quad
       \alpha,\gamma\le2D,\quad\alpha+\gamma\ge h .
\]
In the first coordinate, removing \(Y^D\) and substituting
\(y(1+X)\) gives contributions to the coefficient of \(X^u\) of
the form
\[
  \binom{-D}{u-j}\binom{\alpha}{j}\,y^{j-D}
                       (y-\varepsilon_a)^{\alpha-j},
       \qquad 0\le j\le\min(u,\alpha).
\]
Here \(\binom{-D}l=(-1)^l\binom{D+l-1}l\) is integral.
Since \(j<D\), multiplication of the last two factors by \(q_a^{3D}\)
gives exactly
\[
 q_a^{2D-\alpha+2j}(q_a y^{-1})^{D-j}
       \big[q_a(y-\varepsilon_a)\big]^{\alpha-j}.
\]
The first exponent is nonnegative. This belongs to
\((\sqrt c)^{\alpha-j}\OO_{F'}\). The second variable supplies
\(\gamma-k\) further factors of \(\sqrt c\) after multiplication by
\(q_b^{3D}\), with \(k\le v\). There are at least \(h-m\) such factors
altogether. The quotient is integral in \(F'\) and lies in \(F\),
proving \eqn{transport} without any coprimality assumption.

\phantomsection\label{firstnorm}
\run{From divisibility to an exact zero}
\run{The two computations of the coefficient}
For clarity, put \(b_{kl}=[Y^kZ^l]\Phi\). The division argument
in \sect{transport} uses the identity
\[
  \Phi=Y^{-D}Z^{-D}\sum_{\alpha,\gamma}b_{\alpha\gamma}'
              (Y-\varepsilon_a)^\alpha(Z-\varepsilon_b)^\gamma ,
\]
where the prime distinguishes translated coefficients. To bound
the same number at the four embeddings we use the shorter formula
\[
             A_{uv}=\sum_{k,l} b_{kl}\binom{k}{u}
                                 \binom{l}{v} y^k z^l .
\]
Indeed for any integer \(k\), positive or negative, the coefficient
of \(X^u\) in \((1+X)^k\) is \(\binom{k}{u}\).
The first formula exhibits divisibility. The second keeps each
monomial paired with its own weight, as required in \eqn{rect}.

\run{The norm forces vanishing}
Estimate the numerator instead from the original monomials. The two
binomial coefficients cost at most \(2^{2(D+h)}\), also for negative
exponents. By \eqn{rect}, at each real embedding the log modulus
of the numerator divided by \(hC\) is bounded above by
\[
 0.22+10^7(1/h+1/C)+32/C+2(5000+1)/C
             +30000\,(\log N)/C<0.25 .
\]
The corresponding denominator contribution is at least
\(3/8-1/h>0.36\). The norm of a nonzero algebraic integer is a
nonzero rational integer, as follows by multiplying its conjugates
with their multiplicities. All four absolute values in
\eqn{transport} are below one, hence \(A_{uv}=0\).

Thus \(Y^DZ^D\Phi\) has order at least \(h/4\) at \((y,z)\). Here order
means the least total degree in the translated polynomial. The
clearing monomial is nonzero at that point.

\step{det1}{An integer determinant}
List the nonzero \(Y^DZ^DP_{ij}\) as \(P_1,\dots,P_s\). Their
supports are disjoint, \(s<2\cdot10^7\), and their weighted combination
has order at least \(h/4\). To remove the weights set
\[
 \mathcal E=Y\partial_Y+(2D+1)Z\partial_Z,\qquad
 \Delta_1=\det(\mathcal E^j P_i)_{0\le j<s,\,1\le i\le s}
                                           \in\Z[Y,Z].
\]
Here each column corresponds to one polynomial, with the original
undifferentiated polynomial in the first row.
The substitution \(Y=t,Z=t^{2D+1}\) separates all monomials. Indeed
the exponent in \(Y\) is between \(0\) and \(2D\). It turns \(\mathcal E\)
into \(t\,\dd/\dd t\). If the resulting column polynomials have leading
terms \(a_i t^{b_i}\), the coefficient at degree \(\sum b_i\) is
\(\prod_i a_i\prod_{i<j}(b_j-b_i)\ne0\).
To see this directly, the top term in each row of column \(i\) has
coefficient \(a_i b_i^j\), with a zero coefficient allowed. All choices of
a lower exponent reduce the total degree. Thus \(\Delta_1\ne0\).

Replace any column by the linear combination defining \(Y^DZ^D\Phi\),
with its successive derivatives. Multilinearity multiplies the
determinant by the corresponding nonzero weight. Differentiating \(j\)
times reduces order by at most \(j\). Consequently
\begin{equation}\label{eq:ord1}
       \ord_{(y,z)}\Delta_1\ge h/4-(s-1)>h/5 .
\end{equation}

\run{Degree and coefficient sum}
Write \(\|P\|_1\) for the sum of absolute coefficients. This norm
is submultiplicative by convolution. Each \(P_i\) has
\(\log\|P_i\|_1\le10^8(C+h)\) by the construction. Each application
of \(\mathcal E\) adds at most
\[
   \log\big(2D+(2D+1)2D\big)\le\log(10^{11}h^2)<100h .
\]
Every product in the determinant has total differentiation order
\(s(s-1)/2\), and there are at most \(s!\) products. We obtain
\begin{align}
 \deg\Delta_1&\le4Ds\le d_1 h,\qquad d_1=4\cdot10^{11},\nonumber\\
 \log\|\Delta_1\|_1
 &\le s\log s+s\,10^8(C+h)+50s(s-1)h \nonumber\\
 &\le t_1(C+h),\qquad t_1=10^{17} . \label{eq:norm1}
\end{align}

Here and below degree without a subscript means total degree.
The determinant may have large degree when \(h\) is large. We will
extract a factor for which both degree and logarithmic coefficient
sum are controlled in proportion to its order, and then show that
this order is one.

\phantomsection\label{factor}
\run{Selecting a factor}
For a nonzero polynomial \(A\) write \(\mathfrak m(A)\) for the mean
of \(\log|A|\) over the unit circles in its variables, with normalized
angular measure. For \(A(X)=a\prod_{i=1}^r(X-\alpha_i)\) one has
\begin{equation}\label{eq:mean}
  \mathfrak m(A)=\log|a|+\sum_i\log\max(1,|\alpha_i|).
\end{equation}
Indeed, for \(|w|<1\) the real part of
\(-\sum_{j\ge1}w^je^{ijt}/j\) has mean zero and equals
\(\log|1-we^{it}|\). Factor out a root of modulus greater than one
to reduce to this case. For a root on the circle use rotation and
let \(w\) tend to \(1\) from below. For \(1/2\le w<1\),
\(|1-we^{it}|^2=(1-w)^2+4w\sin^2(t/2)\), so a constant plus
\(|\log|\sin(t/2)||\) is an integrable majorant for the absolute log.

By expanding the product, the coefficient of \(X^j\) is bounded by
\(\binom rj e^{\mathfrak m(A)}\). For a bivariate polynomial, apply
this estimate in \(Y\) on each circle slice. Taking logarithmic
means in \(Z\) bounds the mean for every nonzero coefficient polynomial.
In detail, if \(A=\sum A_j(Z)Y^j\) and its partial degrees are
\(r,s\), we have
\[
  \mathfrak m(A_j)\le\mathfrak m(A)+\log\binom rj,\qquad
  |[Z^i]A_j|\le\binom si\binom rj\exp(\mathfrak m(A)).
\]
The means exist since any one nonzero coefficient polynomial gives
an integrable lower bound for the inner mean, and the positive part
of the integrand is bounded. Summing the coefficient bounds gives
\[
    \mathfrak m(A)\le\log\|A\|_1
       \le\mathfrak m(A)+(\deg_Y A+\deg_Z A)\log 2 .
\]
Factor \(\Delta_1\) into its integer content and primitive irreducibles
\(P\), with repetitions. Means and partial degrees add under products,
and the integer content has nonnegative log modulus. Hence
\(\sum_P\log\|P\|_1\le\log\|\Delta_1\|_1+2\deg(\Delta_1)\log 2\).

\run{Averaging with multiplicity}
Put \(E=10^{13}\) and \(\epsilon=10^{-80}\). By \eqn{tiny} and \eqn{norm1},
\[
 \frac1h\sum_P\left(\frac{\deg P}{E}+
                \frac{\log\|P\|_1}{\epsilon C}\right)
 \le\frac{d_1}{E}+
 \frac{t_1(1/h+1/C)+2d_1/C}{\epsilon}<0.052 .
\]
The lowest homogeneous parts multiply, so orders add. By
\eqn{ord1} some \(P\) of order \(m\ge1\) at \((y,z)\) satisfies
\[
               e=\deg P\le Em,\qquad \log\|P\|_1\le\epsilon Cm.
\]
Here \(e\) denotes a degree, and \(m\) denotes an order of vanishing.

\step{resultant}{Why the selected zero is simple}
Suppose \(m\ge2\). An irreducible polynomial in a single variable
has simple roots in characteristic zero. Thus both variables occur.
Also \(P(y,Z)\) is not identically zero. Otherwise the minimal
polynomial of \(y\) would divide every coefficient in \(Z\), contradicting
irreducibility. The specialization has a zero of order at least \(m\)
at \(z\), so \(r=\deg_Z P\ge m\).

Consider \(R(Y)=\operatorname{Res}_Z(P,P_Z)\). To recall the needed
properties, its Sylvester determinant uses the coefficient rows of
\[
  Z^iP\quad(0\le i<r-1),\qquad Z^jP_Z\quad(0\le j<r).
\]
The rows are independent over \(\Q(Y)\). Indeed \(P\) is irreducible
over this field by Gauss's lemma and is coprime to \(P_Z\).
A dependence \(AP+BP_Z=0\) would force \(P\mid B\) with
\(\deg_Z B<r\), and then \(B=A=0\). Thus \(R\in\Z[Y]\) is nonzero. Here the use of Gauss's lemma
amounts to clearing denominators and removing common factors in
\(\Q[Y]\). For each irreducible \(\pi\in\Q[Y]\), the two primitive
factors reduce to nonzero polynomials in \((\Q[Y]/(\pi))[Z]\).
This ring is a domain, so their product has nonzero reduction for
each \(\pi\). Thus the product is primitive.

\run{A lower bound for the order of the resultant}
Replace \(P,P_Z\) by their translates in \(Z\) by \(z\).
The determinant is unchanged. Translation acts by a triangular
matrix with diagonal one on the coefficient columns, and replacing
powers of \(Z+z\) by powers of \(Z\) in each block is another such
operation on rows. In the column corresponding to \(Z^j\) every
entry is divisible by
\[
                    (Y-y)^{\max(0,m-1-j)} .
\]
This follows from the translated total order of \(P\), since the
derivative loses at most one and row shifts can only decrease the
index of the coefficient read. Factoring these powers from columns
gives \(\ord_y R\ge m(m-1)/2\). By \eqn{mean} and the nonzero integer
leading coefficient,
\[
 \log\|R\|_1\ge\tfrac12m(m-1)\log y\ge(9/40)Cm^2 .
\]

On the other hand, \(\|P_Z\|_1\le e\|P\|_1\), so
\(\|R\|_1\le (2r-1)!\,e^r\|P\|_1^{2r-1}\).
Using \(\log(k!)\le k^2\), \(r\le e\le Em\) gives
\[
 \frac{\log\|R\|_1}{Cm^2}
       \le20E^2/C+2E\epsilon<10^{-60},
\]
a contradiction. We have proved
\begin{equation}\label{eq:smallP}
 0\ne P\in\Z[Y,Z],\qquad P(y,z)=0,\qquad
 \deg P\le E,\quad\log\|P\|_1\le\epsilon C .
\end{equation}

\step{support}{The largest terms of the relation}
Give \(Y^i Z^j\) weight \(iL+jM\), ignoring the coefficient.
There are at least two support points in \eqn{smallP}. The difference
between the two greatest weights, allowing a tie, is at most \(\epsilon\).
Indeed the leading coefficient has modulus at least one, and the
sum of all other terms has modulus at most \(\|P\|_1\) times the
second-largest monomial at \((y,z)\).

Since \(L,M\ge0.9\), the two coordinate differences must have
opposite signs. The primitive direction of their line is \((p,-q)\)
with \(1\le p,q\le E\). Thus
\[
 u=y^pz^{-q},\qquad |pL-qM|\le\epsilon,\qquad |\log u|\le\epsilon C .
\]
Take the point \((i_0,j_0)\) on that line in the support with least
first coordinate. All support points on the line are within
\(E\epsilon\) of the maximum weight. For an off-line point put
\((v,w)=(i-i_0,j-j_0)\). Then
\[
 p|vL+wM|\ge |vq+wp|M-|v|\,|pL-qM|\ge0.9-E\epsilon .
\]
The determinant \(vq+wp\) is a nonzero integer. Hence the difference
\(vL+wM\) has modulus greater than \(1/(2E)\), and must be negative
since \(E\epsilon<1/(2E)\).

Dividing by \(y^{i_0}z^{j_0}\), the on-line terms make up \(G(u)\)
for a nonconstant \(G\in\Z[X]\) with nonzero constant term. Primitivity
ensures integral exponents. The other terms give
\begin{equation}\label{eq:smallG}
 \begin{gathered}
  1\le g=\deg G\le E,\qquad \log\|G\|_1\le\epsilon C,\\
  |G(u)|\le \exp\big((\epsilon-1/(2E))C\big)\le e^{-\delta C},
          \qquad \delta=1/(3E).
 \end{gathered}
\end{equation}
This includes \(G(u)=0\), for instance if all terms are on the line.

\run{Two multipliers for the next interpolation}
Set \(V=W_b/W_a\), \(B_*=pL+qM\). Then \(1.8\le B_*\le4.2\cdot10^{13}\).
The integers
\[
   d_u=q_a^p q_b^q,\qquad d_V=b\,|a n_c-c n_a|
\]
make \(d_u u,d_V V\) algebraic integers. For the latter use
\(aW_a\overline W_a=a n_c-c n_a\ne0\) and integrality of
\(a\overline W_a,bW_b\). Thus \(\log d_u\le2E\log N\),
\(\log d_V\le3C\).

\step{interp2}{The second interpolation}
At each embedding we need the log moduli of \(u,V\). The following
table follows from \eqn{signs} and \eqn{close}. In its final column the
inequality bounds the error of the indicated central value.
\[
\begin{array}{c@{\qquad}r@{\qquad}r@{\qquad}l}
 \toprule
 \text{Signs}&\log|\sigma u|&\text{Centre for }\log|\sigma V|&
                         \text{Absolute error}\\
 \midrule
 (+,+)&\log u&0&<4N/d\\
 (+,-)&B_* C&-2T&\le8C\\
 (-,+)&-B_* C&2T&\le8C\\
 (-,-)&-\log u&0&\le8C\\
 \bottomrule
\end{array}
\]
To offset the terms at the two mixed embeddings take
\[
     J_2=10^{43},\quad \lambda_2=10^{-29},\quad
     \beta=10^{-48},\quad R=2J_2h
\]
and, for \(0\le j<J_2\), define
\[
 I_j=\left\lfloor\frac{2jT}{B_* C}\right\rfloor
           +\{0,\dots,\lfloor\lambda_2 h\rfloor\}.
\]
Successive left endpoints are separated by at least
\(2h/B_*-1>\lambda_2 h\). Since \(T/C<h+1\) and \(B_*\ge1.8\),
these disjoint intervals lie in \([0,R]\).

\run{An integer relation}
Seek integer polynomials \(P_j\) supported on \(I_j\), together with a
polynomial \(Q\) of degree at most \(R-gh\), such that
\begin{equation}\label{eq:relation}
                   \sum_{j=0}^{J_2-1}P_j(X)=G(X)^h Q(X).
\end{equation}
There are \(R+1\) equations. The number of unknowns is less than
\(3J_2h\), and exceeds \(R+1\) by at least
\((J_2\lambda_2-g)h\ge9\cdot10^{13}h\).
The entries have modulus at most \(e^{\epsilon hC}\) by \eqn{smallG}.
For inputs from zero to \(\lfloor e^{\beta hC}\rfloor\), the number of
values per output has log less than \((\beta+2\epsilon)hC\) since
\(\log(9J_2h)<200h<\epsilon hC\). We have
\[
                 9\cdot10^{13}h\beta>2\epsilon(R+1).
\]
Thus two inputs give the same output. Their difference is a nonzero
solution of coefficient bound \(e^{\beta hC}\). At least one \(P_j\ne0\)
since otherwise \(G^hQ=0\) gives \(Q=0\). By disjointness the weighted
polynomial \(P_V(X)=\sum_j V^j P_j(X)\) is nonzero.

\phantomsection\label{atU}
\run{Vanishing at the chosen point}
For \(0\le l\le\lfloor h/2\rfloor\) let \(A_l\) be the coefficient
of \(Z^l\) in \(P_V(u(1+Z))\). The integer
\(D_{\rm clr}=d_V^{J_2}d_u^R\) clears the algebraic denominators. In
units of \(hC\) its cost is
\begin{equation}\label{eq:clr}
 \frac{\log D_{\rm clr}}{hC}
     \le\frac{3J_2}{h}+4J_2 E\frac{\log N}{C}<10^{-42}.
\end{equation}

\run{The small coefficient at the identity}
Use \(P_V=G^hQ+\sum_j(V^j-1)P_j\). In the first term at least \(h-l\)
factors of \(G\) contribute their constant value \(G(u)\). The choices
of nonconstant factors cost at most \(2^h\). For any polynomial \(A\)
the substitution \(X=u(1+Z)\) gives coefficient sum at most
\(\|A\|_1(2\max(1,u))^{\deg A}\). Apply this to \(Q\) and to the
nonconstant factors. Their total degree is at most \(R\).
The log modulus of the contribution from \(G^hQ\), if nonzero, is at most
\[
  -\delta hC/2+\beta h C+200h+(h+R)(\log 2+\epsilon C).
\]
Here \(h\epsilon C\) covers the coefficient sums of the \(G\)'s.
If \(G(u)=0\), the entire contribution vanishes.

For the other sum, \eqn{close} and \(|e^v-1|\le2|v|\) for
\(|v|\le1\) give
\[
   |V^j-1|\le8J_2N/d\le e^{-T},
\]
since \(32J_2N\le e^T\) by \eqn{tiny} and \(d=e^{2T}/4\).
The disjoint intervals contain at most \(R+1\) terms in all, so the
log bound here is
\[
               -T+\beta hC+200h+R(\log2+\epsilon C).
\]
The positive terms in each bound are below \(10^{-36}hC\), using
\(R/h=2\cdot10^{43}\), \(\epsilon=10^{-80}\) and \eqn{tiny}. As
\(\delta/2=1/(6\cdot10^{13})\) and \(T\ge hC\), even after summing
the contributions we have, whenever \(A_l\ne0\),
\begin{equation}\label{eq:id}
                   \log|A_l|<-10^{-14}hC .
\end{equation}

\run{The two mixed embeddings}
For \(k\in I_j\), \(|kB_* C-2jT|\le B_*C(\lambda_2 h+1)\).
For either mixed embedding the binomial cost is at most
\(\binom{k}{l}\le2^R\) per term. The resulting bound is
\[
 \frac{\log|\sigma A_l|}{hC}
 \le B_*(\lambda_2+1/h)+8J_2/h+\beta+200/C+2J_2/C<10^{-15}.
\]

\step{det2}{The last determinant}
At the \((-,-)\) embedding use \(|\log u|\le\epsilon C\).
The same sum over the original monomials gives
\[
  \frac{\log|\sigma A_l|}{hC}
       \le 8J_2/h+\beta+200/C+2J_2(1/C+\epsilon)<10^{-36}.
\]
Thus, if \(A_l\ne0\), the log norm divided by \(hC\) satisfies
\[
 \frac{\log|\Norm_{F/\Q}(D_{\rm clr}A_l)|}{hC}
 <-10^{-14}+2\cdot10^{-15}+10^{-36}+4\cdot10^{-42}<0 .
\]
This counts the denominator in \eqn{clr} at all four embeddings.
The norm is a nonzero integer, a contradiction. All the indicated
coefficients vanish. Since \(u\ne0\), \(P_V\) has order at least
\(h/2\) at \(u\).

\run{Removing the multipliers once more}
Use the \(s\le J_2\) nonzero \(P_j\) from \eqn{relation} as columns
and form the determinant \(D_2(X)\) with rows given by applying
\((X\,\dd/\dd X)^i\) for \(0\le i<s\). Its leading coefficient is
nonzero by the same Vandermonde computation as in \sect{det1}. Replacing
a column by the weighted sum multiplies the determinant by a nonzero
scalar. Hence \(D_2\in\Z[X]\) has order at least
\(h/2-(s-1)>h/3\) at \(u\).

Its derivatives have rational coefficients. They therefore vanish to
the required orders at the conjugate
\(u^{(+,-)}=y^p z^q=\exp(B_* C)\). By \eqn{mean},
\[
                \log\|D_2\|_1\ge(h/3)B_* C\ge0.6hC .
\]
On the other hand each polynomial has coefficient sum at most
\((R+1)e^{\beta hC}\) and each differentiation multiplies this bound
by at most \(R\). Since \(\log(R+1)<200h\), this gives
\[
  \log\|D_2\|_1\le s\log s+s(\beta hC+200h)+100s^2 h<0.001hC .
\]
Indeed \(J_2\beta=10^{-5}\), \(J_2^2/C\le10^{-14}\). This
contradiction proves Proposition 5.\qedmark

\clearpage
\section[Simultaneous approximation]{Proof of the approximation lemma}\label{resproof}
We supply the residue argument for the form of simultaneous approximation
used in \sect{bennett} and \sect{extension}. We follow the construction
of \cite[\S3]{Ben}, with a direct calculation of the determinant
and numerical estimates for \(\eta\le1/2048\).
Retain \(d_0,d_1,d_2,T,\Pi,\zeta,\gamma,L,P_*\) from the
\hyperref[approxlemma]{approximation lemma}. Set \(A(Z)=\prod_j(Z-d_j)\).

\step{respolys}{The residue polynomials}
For \(k\ge1\) integral and \(0\le i,j\le2\), define
\[
 P_{ij}(x)=\frac{1}{\sqrt{1+d_jx}}\operatorname*{Res}_{Z=d_j}
       \frac{(1+Zx)^{k+1/2}}{(Z-d_i)A(Z)^k},\qquad
 I_i(x)=\sum_j P_{ij}(x)\sqrt{1+d_jx},
\]
using square roots with value one at \(x=0\). Put \(r_l=k+\mathbf1_{l=i}\).
In the local variable \(t=Z-d_j\), \(P_{ij}(x)\) is the coefficient of
\(t^{r_j-1}\) in
\[
 \left(\sum_{\nu=0}^k\binom{k+1/2}{\nu}(xt)^\nu(1+d_jx)^{k-\nu}\right)
                 \prod_{l\ne j}(d_j-d_l+t)^{-r_l}.
\]
Thus \(P_{ij}\) has degree at most \(k\).
The denominator of \(\binom{k+1/2}{\nu}\) divides \(4^\nu\), since
\((1+4t)^k\sqrt{1+4t}\) has integer coefficients. Indeed the radical
has coefficients \(2(-1)^{m-1}\binom{2m-2}{m-1}/m\) for \(m\ge1\),
twice signed Catalan numbers. Each difference in the denominator
has exponent at most \(r_l+r_j-1\le2k\) for \(l\ne j\). It follows that
\[
                 C_k P_{ij}(1/T)\in\Z,\qquad C_k=(4T\Pi^2)^k .
\]

\step{resdet}{The determinant}
For the matrix \(P(x)=(P_{ij}(x))\) we claim
\begin{equation}\label{eq:resdet}
 \det P(x)=\frac{(-1)^k(3k)!}{(k!)^3\Pi^{2k}}
                   \binom{k+1/2}{3k}x^{3k}.
\end{equation}
First consider the three offsets as independent variables.
The row sums of \(P(0)\) vanish by decay at infinity. Its column sums vanish
since \(\sum_i((Z-d_i)A^k)^{-1}=-(A^{-k})'/k\) has zero residues.
Hence all signed cofactors coincide, say with value \(C\).
Indeed if the rank is below two they vanish, and otherwise both kernels
are generated by the all-ones vector.

Only differences of offsets occur in the denominators at zero.
At a collision of two offsets choose a minor retaining one of the
two corresponding columns and the unaffected column.
The latter column is regular there, and the former has pole order at
most \(2k\) by the coefficient formula. Thus \(\Pi^{2k}C\) is a polynomial.
Scaling \(Z\) and all three offsets shows that the entries at \(x=0\)
are homogeneous of degree \(-3k\) in the offsets. Consequently
\(\Pi^{2k}C\) has degree zero and is constant.

To compute the constant take the offsets \(0,t,1\), let \(t\to0\)
and use the minor with rows and columns 0 and 2. In \(P_{00}(0)\)
we take the coefficient of \(Z^k\) in \((Z-t)^{-k}(Z-1)^{-k}\).
The term of highest pole order in \(t\) comes from taking all \(k\)
powers from the first factor. At the pole \(Z=1\) the regular factor
for \(P_{22}(0)\) tends to \(Z^{-2k}\). Hence
\[
 t^{2k}P_{00}(0)\to\binom{2k-1}{k},\qquad
 P_{22}(0)\to(-1)^k\binom{3k-1}{k}.
\]
Also \(P_{02}(0)=O(1)\) and \(P_{20}(0)=O(t^{1-2k})\), since for
the latter the local coefficient required has degree \(k-1\).
As \(\Pi=t(1-t)\), this gives
\[
 \Pi^{2k}C=(-1)^k\binom{2k-1}{k}\binom{3k-1}{k}
          =\frac{(-1)^k(3k)!}{3(k!)^3}.
\]

Now restore the zero offset. Replacing its column by \((I_i(x))_i\)
leaves the determinant unchanged. For \(l<3k\) the sum of the finite
residues of \(Z^l/((Z-d_i)A^k)\) vanishes, and for \(l=3k\) it is
one by the coefficient of \(Z^{-1}\) at infinity.
It follows by expansion at \(x=0\) that
\(I_i(x)=\binom{k+1/2}{3k}x^{3k}+O(x^{3k+1})\) for all \(i\).
The determinant has degree at most \(3k\), and its coefficient of
degree \(3k\) is \(3C\binom{k+1/2}{3k}\). This proves \eqn{resdet},
in particular \(\det P(1/T)\ne0\).

\step{resanalytic}{Estimates for individual residues and their sum}
\run{Individual residues}
Use the circle centered at \(d_j\) with radius \(r\) half the nearest
gap. Then \(|Z-d_i|\ge r\) on the circle. Since one offset is zero,
\(|Z|\le3\eta T/2\). We have \(|A(Z)|\ge\zeta/8\) on all three circles.
Indeed at an end offset the lower bounds from the reverse triangle
inequality are \(h^2(h+2h')/8\) and \((h')^2(h'+2h)/8\), both at least
\(\zeta/8\). At the middle offset orient the gap \(h\) to the left.
With \(r=h/2\), the squared product of the other distances is
\[
 (h^2+r^2+2hr\cos\phi)((h')^2+r^2-2h'r\cos\phi).
\]
It is concave in \(\cos\phi\). The two endpoints give values for
\(|A|\) of \(\zeta/8\) and \(3h^2(2h'-h)/8\ge\zeta/8\).
The residue integral therefore gives
\[
 |P_{ij}(1/T)|\le
 \sqrt{\frac{1+3\eta/2}{1-\eta}}\left(\frac{8(1+3\eta/2)}{\zeta}\right)^k
 \le 1.01(8.01/\zeta)^k.
\]

\run{Sum of the residues}
Use the branch cut \((-\infty,-T]\). At infinity the integrand is
\(O(|Z|^{-2k-1/2})\), and at \(-T\) it vanishes. The outer circle and
the small circle around \(-T\) thus contribute zero in the limit.
The jump has twice the modulus of either boundary value. On putting
\(Z=-T(1+t)\) we have \(|Z-d_j|\ge T(1-\eta)(1+t)\).
Deformation of the contour gives
\[
 |I_i(1/T)|\le\frac{(1-\eta)^{-3k-1}}{\pi T^{3k}}
 \int_0^\infty\frac{t^{k+1/2}}{(1+t)^{3k+1}}\,\dd t
 <\frac{0.43}{(6.72 T^3)^k}.
\]
Indeed the integral at \(k=1\) is \(\mathrm B(5/2,3/2)=\pi/16\).
Each increment of \(k\) multiplies the integrand by
\(t/(1+t)^3\le4/27\). Finally \(6.75(1-\eta)^3>6.72\) and
\(27/(64(1-\eta))<0.43\).

\run{Conclusion of the lemma}
Write \(E=\max_j|\sqrt{1+d_j/T}-p_j/q|\). Take
\(k=1+\lfloor\log q/\log L\rfloor\), so \(q<L^k\) also for \(q=1\).
Since the zero-offset numerator equals \(q\), the vector of numerators
is nonzero and one approximation is exact. By \eqn{resdet} some row
therefore gives a nonzero integer. The two estimates just proved give
\[
 1\le\left|C_k\sum_j P_{ij}(1/T)p_j\right|
 \le q C_k|I_i(1/T)|+2q E C_k\max_j|P_{ij}(1/T)|
 <0.43qL^{-k}+2.02qP_*^k E .
\]
Here \(4\cdot8.01=32.04\) and \(6.72/4=1.68\).
Since \(P_*>1\), \(P_*^k\le P_* q^{\lambda-1}\).
Now \(2.02\cdot32.04<0.57\cdot130\) proves
\(E>q^{-\lambda}/(130T\gamma)\), as claimed.\qedmark

\medskip
\noindent\textbf{Acknowledgement.}
A question of A.~Dujella prompted the comparison with Section 5.2 of
\cite{book}. The interpolation argument and parts of the Pell comparison
adapt work of A.~Dujella, M.~Kazalicki and S.~Slijepčević \cite{S}
under the \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International} licence. The adaptations include explicit
interpolation parameters, rational reductions for nonsquare shifts and
bounds for the logarithmic comparisons.

\clearpage\begingroup\small
\phantomsection\pdfbookmark[1]{References}{bib}

\endgroup

\medskip
\noindent\textbf{AI disclosure and verification status.}
This preprint was developed in an extended collaboration between the contributor
and OpenAI's ChatGPT. The contributor selected the problem, directed the
investigation, discussed mathematical approaches, and requested revisions and
repeated checks. ChatGPT played a substantial role in exploring proof strategies,
developing the mathematical arguments, preparing the manuscript and computational
checks, and conducting AI-assisted audits. The manuscript text is primarily
AI-generated. The contributor has personally checked and understood some parts
of the contribution, but the complete proposed proof has not yet undergone
independent human verification. This version is shared to make the proposed arguments
available for mathematical scrutiny and discussion. A detailed human review and
revision are planned. The AI-assisted audits and computational checks are not a
substitute for a complete mathematical verification or peer review.

\end{document}